\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{caption}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18} 
\usetikzlibrary{arrows.meta,positioning,calc}

\definecolor{NavyLink}{HTML}{1D3B60}
\definecolor{PlotBlue}{HTML}{1F4E79}
\definecolor{PlotRed}{HTML}{A63628}
\definecolor{PlotTeal}{HTML}{1E6B5C}
\definecolor{PlotSlate}{HTML}{5C6B7A}
\definecolor{PlotAmber}{HTML}{B36B00}
\definecolor{PlotViolet}{HTML}{6B3FA0}

\PassOptionsToPackage{hyphens}{url}
\usepackage[
  colorlinks=true,
  linkcolor=NavyLink,
  citecolor=NavyLink,
  urlcolor=NavyLink,
  pdftitle={Phase Transitions, Re-Entrant Dimension Cutoffs, and Weighted Attainment for the Planar Cut-Rank Integral on Rectangles and the Unit Square},
  pdfauthor={Chris Heddon}
]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}

\makeatletter
\renewcommand*\l@section[2]{%
  \ifnum \c@tocdepth >\z@
    \addpenalty\@secpenalty
    \addvspace{0.06em \@plus\p@}%
    \setlength\@tempdima{1.5em}%
    \begingroup
      \parindent \z@ \rightskip \@pnumwidth
      \parfillskip -\@pnumwidth
      \leavevmode \bfseries
      \advance\leftskip\@tempdima
      \hskip -\leftskip
      #1\nobreak\hfil \nobreak\hb@xt@\@pnumwidth{\hss #2}\par
    \endgroup
  \fi}
\makeatother

\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\spfun}{sp}

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\cF}{\mathcal{F}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\LeanSym}[1]{\texttt{\small #1}}

\newcommand{\HexagonPaperOne}{2612.02431}

\newcommand{\valFourThirdsGMax}{1.730986}
\newcommand{\valFourThirdsGRun}{1.695865}
\newcommand{\valFourThirdsSpec}{0.211723}
\newcommand{\valFourThirdsSpecCut}{0.170275}
\newcommand{\valFourThirdsSpecSecond}{0.142748}

\newcommand{\valTauFour}{0.9313}

\newcommand{\valTauFive}{1.0866}
\newcommand{\valRFive}{1.2443}

\newcommand{\valRSix}{1.2347}

\newcommand{\PaperTableTransitions}{%
  {\renewcommand{\arraystretch}{1.25}%
  \begin{tabular}{@{}clcccc@{}}
    \toprule
    Crossing & Transition ($R\uparrow$) & Certified $t$-bracket & $\tau_k$ & $R(\tau_k)$ & $G_2(R(\tau_k))$ (nats) \\
    \midrule
    $\tau_{7}$ & $A \to B$ & $(23/20,\, 15/13)$ & $1.150959$ & $1.186205$ & $1.590861$ \\
    $\tau_{6}$ & $B \to C$ & $(12/11,\, 10/9)$ & $1.096720$ & $1.234732$ & $1.625068$ \\
    $\tau_{5}$ & $C \to D$ & $(1,\, 12/11)$ & $1.086625$ & $1.244259$ & $1.631920$ \\
    $\tau_{4}$ & $D \to C$ & $(4/5,\, 1)$ & $0.931320$ & $1.414888$ & $1.754234$ \\
    $\tau_{3}$ & $C \to E$ & $(3/4,\, 4/5)$ & $0.782681$ & $1.637026$ & $1.912502$ \\
    $\tau_{2}$ & $E \to F$ & $(2/3,\, 7/10)$ & $0.694979$ & $1.809952$ & $2.045979$ \\
    $\tau_{1}$ & $F \to C$ & $(1/2,\, 3/5)$ & $0.538386$ & $2.251353$ & $2.346468$ \\
    \bottomrule
  \end{tabular}}%
}

\newcommand{\valAspectTwoDTwoOpt}{0.249125}
\newcommand{\valAspectTwoDTwoRun}{0.190722}
\newcommand{\valAspectTwoDTwoGap}{0.058402}
\newcommand{\valAspectTwoAlpha}{0.618034}
\newcommand{\valAspectTwoShift}{0.721818}
\newcommand{\valAspectTwoExpShift}{2.058171}
\newcommand{\valAspectTwoJump}{0.529517}
\newcommand{\valAspectTwoRealCross}{22.3153}
\newcommand{\valAspectTwoDTwentyTwoDiff}{2.6884}
\newcommand{\valAspectTwoDTwentyThreeDiff}{-5.6196}

\newcommand{\valAspectTwoRealGapInf}{7.4644}

\newcommand{\PaperTableAspectTwo}{%
  \begin{tabular}{@{}rrrrrl@{}}
    \toprule
    $d$ & $W(\log d, \log 2)$ & $W(\log d, \log 3)$ & $10^4 (W_3 - W_2)$ & $10^5 (W_{\mathrm{real}} - W_2)$ & Regime \\
    \midrule
    $2$ & $\valAspectTwoDTwoOpt$ & \multicolumn{1}{c}{--} & \multicolumn{1}{c}{--} & \multicolumn{1}{c}{--} & Isolated binary max ($\{P,Q\}$) \\
    $3$ & $0.497941$ & $0.555188$ & $572.470678$ & $138.1284$ & Size-$3$ beats size-$2$ \\
    $10$ & $1.582422$ & $1.602066$ & $196.434297$ & $76.7372$ & Size-$3$ beats size-$2$ \\
    $20$ & $2.341183$ & $2.343324$ & $21.414697$ & $47.2279$ & Size-$3$ beats size-$2$ \\
    $21$ & $2.396686$ & $2.397853$ & $11.671494$ & $45.5916$ & Size-$3$ beats size-$2$ \\
    $22$ & $2.449807$ & $2.450076$ & $2.688417$ & $44.0837$ & Size-$3$ beats size-$2$ \\
    $23$ & $2.500743$ & $2.500181$ & $-5.619636$ & $42.6899$ & Size-$2$ global max \\
    $24$ & $2.549667$ & $2.548334$ & $-13.325601$ & $41.3977$ & Size-$2$ global max \\
    $30$ & $2.808440$ & $2.803449$ & $-49.917850$ & $35.2706$ & Size-$2$ global max \\
    $100$ & $4.247952$ & $4.231628$ & $-163.247594$ & $16.3981$ & Size-$2$ global max \\
    \bottomrule
  \end{tabular}%
}

\newcommand{\PaperTableAsymptotics}{%
  \begin{tabular}{@{}rrrrr@{}}
    \toprule
    Aspect $R$ & Center $2/R$ & Slope $\alpha(R)$ & Shift $c_{\mathrm{shift}}(R)$ & Centered offset $c_{\mathrm{off}}(R)$ \\
    \midrule
    $4/3$ & $1.500000$ & $0.500000$ & $0.000000$ & $-1.155245$ \\
    $3/2$ & $1.333333$ & $0.535184$ & $0.234947$ & $-1.243394$ \\
    $2$ & $1.000000$ & $0.618034$ & $0.721818$ & $-1.465538$ \\
    $3$ & $0.666667$ & $0.720759$ & $1.264308$ & $-2.368939$ \\
    $4$ & $0.500000$ & $0.780776$ & $1.587746$ & $-2.629618$ \\
    $5$ & $0.400000$ & $0.819804$ & $1.818023$ & $-2.830144$ \\
    \bottomrule
  \end{tabular}%
}

\newcommand{\valSquareS}{0.292893}
\newcommand{\valSquareT}{0.414214}
\newcommand{\valEvenSixBench}{0.932818}
\newcommand{\valEvenSixGainFour}{-81.5823}
\newcommand{\valEvenSixGainSix}{16.3497}
\newcommand{\valEvenSevenGainFour}{68.1727}

\newcommand{\PaperTableEvenSquare}{%
  \begin{tabular}{@{}rrrrl@{}}
    \toprule
    $d$ & $B_{\mathrm{even}}(d)$ (nats) & $10^4 \Delta_4(d)$ & $10^4 \Delta_6(d)$ & Even-$m \ge 4$ regime (\cref{cor:even-square}) \\
    \midrule
    $2$ & $0.184858$ & $-311.287436$ & $-174.833725$ & Balanced $P_d,Q_d$ global max (all even $m$) \\
    $3$ & $0.423182$ & $-428.214049$ & $-220.352078$ & Balanced $P_d,Q_d$ global max (all even $m$) \\
    $4$ & $0.624445$ & $-363.046319$ & $-164.940550$ & Balanced $P_d,Q_d$ global max (all even $m$) \\
    $5$ & $0.791572$ & $-231.456966$ & $-77.380667$ & Balanced $P_d,Q_d$ global max (all even $m$) \\
    $6$ & $0.932818$ & $-81.582311$ & $16.349709$ & Reversal for even $m \ge 6$ ($m=4$ in~\cite{heddon2026square}) \\
    $7$ & $1.054559$ & $68.172732$ & $107.140120$ & Reversal for all even $m \ge 4$ \\
    $8$ & $1.161288$ & $210.968168$ & $192.026154$ & Reversal for all even $m \ge 4$ \\
    $10$ & $1.341545$ & $468.658757$ & $342.304418$ & Reversal for all even $m \ge 4$ \\
    \bottomrule
  \end{tabular}%
}

\newcommand{\PaperTableWeightedSquare}{%
  \begin{tabular}{@{}rrrrrr@{}}
    \toprule
    $d$ & $F(d)$ (nats) & $R_{\mathrm{m}}(d)$ ($6$-block) & $\delta(d) = \tfrac{2}{d+1}$ & $R_{\mathrm{m}}(d) - \delta(d)$ & $R_{\mathrm{m}}(d) + \delta(d)$ \\
    \midrule
    $6$ & $0.936483$ & $5.670327$ & $0.285714$ & $5.384613$ & $5.956042$ \\
    $8$ & $1.186108$ & $1.991821$ & $0.222222$ & $1.769599$ & $2.214043$ \\
    $12$ & $1.575187$ & $0.953935$ & $0.153846$ & $0.800089$ & $1.107781$ \\
    $16$ & $1.873261$ & $0.667254$ & $0.117647$ & $0.549607$ & $0.784901$ \\
    $64$ & $3.486533$ & $0.216687$ & $0.030769$ & $0.185918$ & $0.247456$ \\
    $256$ & $5.274030$ & $0.095813$ & $0.007782$ & $0.088031$ & $0.103595$ \\
    \bottomrule
  \end{tabular}%
}

\newcommand{\valFigOneXMin}{0.42}
\newcommand{\valFigOneXMax}{1.30}
\newcommand{\valJumpL}{3.7871}
\newcommand{\valJumpD}{44.13}
\newcommand{\valJumpV}{6.9636}
\newcommand{\valJumpGap}{0.6106}
\newcommand{\valPhiFortyFiveEnd}{2.784767}
\newcommand{\valPhiFortyFiveInt}{2.785762}

\newcommand{\PaperFigBinaryPhases}{%
  \begin{tikzpicture}
    \begin{axis}[
      name=fig1a,
      width=0.45\textwidth,
      height=5.6cm,
      xmin=0.42, xmax=1.30,
      ymin=-0.16, ymax=0.22,
      xtick={0.5, 0.7, 0.9, 1.1, 1.3},
      xlabel={Aspect coordinate $t(R) = \frac{2}{R + \sqrt{1+R^2} - 1}$},
      ylabel={Relative gap $q_t(F_k) - q_t(C)$},
      title={\small\bfseries (a) Binary max-defect envelope ($d=2$)},
      grid=major,
      grid style={PlotSlate!15},
      tick label style={font=\scriptsize},
      label style={font=\footnotesize},
      legend style={font=\scriptsize, at={(0.5,-0.28)}, anchor=north, legend columns=6, column sep=3pt, draw=PlotSlate!40, fill=white, inner xsep=3pt},
    ]
      \addplot[thick, PlotBlue, solid] coordinates {(1.0400,-0.1939) (1.0600,-0.1602) (1.0800,-0.1257) (1.0866,-0.1141) (1.0967,-0.0962) (1.1000,-0.0904) (1.1200,-0.0544) (1.1400,-0.0177) (1.1510,0.0027) (1.1600,0.0197) (1.1800,0.0579) (1.2000,0.0968) (1.2200,0.1364) (1.2400,0.1768) (1.2600,0.2179) (1.2800,0.2597)};
      \addlegendentry{A}
      \addplot[thick, PlotTeal, dashed] coordinates {(0.9200,-0.2054) (0.9313,-0.1935) (0.9400,-0.1843) (0.9600,-0.1627) (0.9800,-0.1405) (1.0000,-0.1178) (1.0200,-0.0945) (1.0400,-0.0706) (1.0600,-0.0462) (1.0800,-0.0213) (1.0866,-0.0129) (1.0967,-0.0000) (1.1000,0.0042) (1.1200,0.0303) (1.1400,0.0154) (1.1510,0.0027) (1.1600,-0.0079) (1.1800,-0.0316) (1.2000,-0.0556) (1.2200,-0.0800) (1.2400,-0.1046) (1.2600,-0.1296) (1.2800,-0.1549) (1.3000,-0.1805)};
      \addlegendentry{B}
      \addplot[thick, PlotSlate, densely dotted] coordinates {(0.4200,0.0000) (0.4400,0.0000) (0.4600,0.0000) (0.4800,0.0000) (0.5000,0.0000) (0.5200,0.0000) (0.5384,0.0000) (0.5400,0.0000) (0.5600,0.0000) (0.5800,0.0000) (0.6000,0.0000) (0.6200,0.0000) (0.6400,0.0000) (0.6600,0.0000) (0.6800,0.0000) (0.6950,0.0000) (0.7000,0.0000) (0.7200,0.0000) (0.7400,0.0000) (0.7600,0.0000) (0.7800,0.0000) (0.7827,0.0000) (0.8000,0.0000) (0.8200,0.0000) (0.8400,0.0000) (0.8600,0.0000) (0.8800,0.0000) (0.9000,0.0000) (0.9200,0.0000) (0.9313,0.0000) (0.9400,0.0000) (0.9600,0.0000) (0.9800,0.0000) (1.0000,0.0000) (1.0200,0.0000) (1.0400,0.0000) (1.0600,0.0000) (1.0800,0.0000) (1.0866,0.0000) (1.0967,0.0000) (1.1000,0.0000) (1.1200,0.0000) (1.1400,0.0000) (1.1510,0.0000) (1.1600,0.0000) (1.1800,0.0000) (1.2000,0.0000) (1.2200,0.0000) (1.2400,0.0000) (1.2600,0.0000) (1.2800,0.0000) (1.3000,0.0000)};
      \addlegendentry{C}
      \addplot[thick, PlotRed, solid] coordinates {(0.7800,-0.2016) (0.7827,-0.1984) (0.8000,-0.1774) (0.8200,-0.1524) (0.8400,-0.1267) (0.8600,-0.1003) (0.8800,-0.0731) (0.9000,-0.0452) (0.9200,-0.0165) (0.9313,-0.0000) (0.9400,0.0128) (0.9600,0.0429) (0.9800,0.0738) (1.0000,0.1054) (1.0200,0.0817) (1.0400,0.0576) (1.0600,0.0331) (1.0800,0.0083) (1.0866,-0.0000) (1.0967,-0.0127) (1.1000,-0.0169) (1.1200,-0.0425) (1.1400,-0.0684) (1.1510,-0.0828) (1.1600,-0.0948) (1.1800,-0.1215) (1.2000,-0.1486) (1.2200,-0.1760) (1.2400,-0.2038)};
      \addlegendentry{D}
      \addplot[thick, PlotAmber, dashdotted] coordinates {(0.4800,-0.2058) (0.5000,-0.1863) (0.5200,-0.1665) (0.5384,-0.1481) (0.5400,-0.1464) (0.5600,-0.1260) (0.5800,-0.1053) (0.6000,-0.0842) (0.6200,-0.0628) (0.6400,-0.0411) (0.6600,-0.0190) (0.6800,0.0034) (0.6950,0.0203) (0.7000,0.0261) (0.7200,0.0491) (0.7400,0.0533) (0.7600,0.0285) (0.7800,0.0034) (0.7827,0.0000) (0.8000,-0.0219) (0.8200,-0.0475) (0.8400,-0.0732) (0.8600,-0.0992) (0.8800,-0.1255) (0.9000,-0.1519) (0.9200,-0.1786) (0.9313,-0.1938) (0.9400,-0.2055)};
      \addlegendentry{E}
      \addplot[thick, PlotViolet, densely dashed] coordinates {(0.4200,-0.1721) (0.4400,-0.1448) (0.4600,-0.1168) (0.4800,-0.0881) (0.5000,-0.0586) (0.5200,-0.0284) (0.5384,-0.0000) (0.5400,0.0025) (0.5600,0.0342) (0.5800,0.0666) (0.6000,0.0997) (0.6200,0.1275) (0.6400,0.0994) (0.6600,0.0710) (0.6800,0.0422) (0.6950,0.0203) (0.7000,0.0130) (0.7200,-0.0166) (0.7400,-0.0465) (0.7600,-0.0769) (0.7800,-0.1075) (0.7827,-0.1117) (0.8000,-0.1386) (0.8200,-0.1701) (0.8400,-0.2019)};
      \addlegendentry{F}
      \addplot[only marks, mark=*, mark size=1.7pt, black, forget plot] coordinates {(0.5384,0.0000) (0.6950,0.0203) (0.7827,0.0000) (0.9313,0.0000) (1.0866,0.0000) (1.0967,0.0000) (1.1510,0.0027)};
      \node[font=\scriptsize, text=PlotViolet, anchor=south] at (axis cs:0.61,0.125) {$F$};
      \node[font=\scriptsize, text=PlotAmber, anchor=south] at (axis cs:0.74,0.055) {$E$};
      \node[font=\scriptsize, text=PlotRed, anchor=south] at (axis cs:1.00,0.108) {$D$};
      \node[font=\scriptsize, text=PlotTeal, anchor=south] at (axis cs:1.125,0.032) {$B$};
      \node[font=\scriptsize, text=PlotBlue, anchor=east] at (axis cs:1.25,0.175) {$A$};
      \node[font=\scriptsize, text=PlotSlate, anchor=north] at (axis cs:0.46,-0.01) {$C$};
      \node[font=\scriptsize, text=PlotSlate, anchor=north] at (axis cs:0.86,-0.01) {$C$};
    \end{axis}
    \begin{axis}[
      at={(fig1a.east)},
      anchor=west,
      xshift=1.70cm,
      width=0.45\textwidth,
      height=5.6cm,
      xmin=1.68, xmax=2.01,
      ymin=-6.5, ymax=2.4,
      xtick={1.7, 1.8, 1.9, 2.0},
      xlabel={Normalized parameter $v / L$},
      ylabel={$10^3\bigl[\Phi_{4/3}(L,v) - \Phi_{4/3}(L,2L)\bigr]$},
      title={\small\bfseries (b) Discontinuous jump at $R = 4/3$},
      grid=major,
      grid style={PlotSlate!15},
      tick label style={font=\scriptsize},
      label style={font=\footnotesize},
      legend style={font=\scriptsize, at={(0.5,-0.28)}, anchor=north, legend columns=3, column sep=3pt, draw=PlotSlate!40, fill=white, inner xsep=3pt},
    ]
      \addplot[thick, PlotSlate, dashed] coordinates {(1.6800,-14.3128) (1.6880,-13.4451) (1.6960,-12.6298) (1.7040,-11.8647) (1.7120,-11.1478) (1.7200,-10.4769) (1.7280,-9.8499) (1.7360,-9.2645) (1.7440,-8.7187) (1.7520,-8.2103) (1.7600,-7.7372) (1.7680,-7.2972) (1.7760,-6.8881) (1.7840,-6.5078) (1.7920,-6.1543) (1.8000,-5.8254) (1.8080,-5.5190) (1.8160,-5.2331) (1.8240,-4.9656) (1.8320,-4.7145) (1.8400,-4.4778) (1.8480,-4.2535) (1.8560,-4.0397) (1.8640,-3.8344) (1.8720,-3.6359) (1.8800,-3.4422) (1.8880,-3.2516) (1.8960,-3.0623) (1.9040,-2.8726) (1.9120,-2.6807) (1.9200,-2.4851) (1.9280,-2.2842) (1.9360,-2.0765) (1.9440,-1.8604) (1.9520,-1.6345) (1.9600,-1.3975) (1.9680,-1.1479) (1.9760,-0.8846) (1.9840,-0.6063) (1.9920,-0.3118) (2.0000,0.0000)};
      \addlegendentry{$L = \log 40$}
      \addplot[thick, PlotBlue, solid] coordinates {(1.6800,-5.5562) (1.6880,-4.8723) (1.6960,-4.2451) (1.7040,-3.6725) (1.7120,-3.1521) (1.7200,-2.6815) (1.7280,-2.2584) (1.7360,-1.8803) (1.7440,-1.5451) (1.7520,-1.2501) (1.7600,-0.9932) (1.7680,-0.7719) (1.7760,-0.5840) (1.7840,-0.4269) (1.7920,-0.2985) (1.8000,-0.1963) (1.8080,-0.1182) (1.8160,-0.0617) (1.8240,-0.0247) (1.8320,-0.0049) (1.8400,-0.0002) (1.8480,-0.0082) (1.8560,-0.0269) (1.8640,-0.0542) (1.8720,-0.0880) (1.8800,-0.1263) (1.8880,-0.1670) (1.8960,-0.2083) (1.9040,-0.2482) (1.9120,-0.2849) (1.9200,-0.3165) (1.9280,-0.3414) (1.9360,-0.3579) (1.9440,-0.3642) (1.9520,-0.3588) (1.9600,-0.3403) (1.9680,-0.3070) (1.9760,-0.2577) (1.9840,-0.1909) (1.9920,-0.1054) (2.0000,0.0000)};
      \addlegendentry{$L = L_*$}
      \addplot[thick, PlotRed, solid] coordinates {(1.6800,-3.7613) (1.6880,-3.1151) (1.6960,-2.5267) (1.7040,-1.9936) (1.7120,-1.5135) (1.7200,-1.0840) (1.7280,-0.7028) (1.7360,-0.3673) (1.7440,-0.0753) (1.7520,0.1758) (1.7600,0.3883) (1.7680,0.5647) (1.7760,0.7073) (1.7840,0.8185) (1.7920,0.9008) (1.8000,0.9564) (1.8080,0.9877) (1.8160,0.9971) (1.8240,0.9868) (1.8320,0.9591) (1.8400,0.9163) (1.8480,0.8607) (1.8560,0.7943) (1.8640,0.7193) (1.8720,0.6379) (1.8800,0.5521) (1.8880,0.4639) (1.8960,0.3754) (1.9040,0.2885) (1.9120,0.2050) (1.9200,0.1268) (1.9280,0.0557) (1.9360,-0.0066) (1.9440,-0.0585) (1.9520,-0.0982) (1.9600,-0.1243) (1.9680,-0.1352) (1.9760,-0.1296) (1.9840,-0.1061) (1.9920,-0.0633) (2.0000,0.0000)};
      \addlegendentry{$L = \log 45$}
      \addplot[PlotSlate!70, dotted, forget plot] coordinates {(1.68,0) (2.01,0)};
      \addplot[only marks, mark=*, mark size=2.0pt, PlotBlue, forget plot] coordinates {(1.8388,0.0000) (2.0000,0.0000)};
      \node[font=\scriptsize, text=PlotBlue, anchor=north] at (axis cs:1.84,-0.32) {Tie at $L_*$};
      \node[font=\scriptsize, text=PlotRed, anchor=south] at (axis cs:1.82,1.18) {$\log 990$};
    \end{axis}
  \end{tikzpicture}%
}

\newcommand{\PaperFigAspectTwoCutoff}{%
  \begin{tikzpicture}
    \begin{axis}[
      name=fig2a,
      width=0.45\textwidth,
      height=5.6cm,
      xmin=0.55, xmax=1.15,
      ymin=-10.0, ymax=6.2,
      xtick={0.6, 0.7, 0.8, 0.9, 1.0, 1.1},
      xlabel={Parallel wire parameter $c$ (nats)},
      ylabel={$10^3\bigl[W(\log d, c) - W(\log d, \log 2)\bigr]$},
      title={\small\bfseries (a) Sharp $d=22 \to 23$ cutoff at $R = 2$},
      grid=major,
      grid style={PlotSlate!15},
      tick label style={font=\scriptsize},
      label style={font=\footnotesize},
      legend style={font=\scriptsize, at={(0.5,-0.28)}, anchor=north, legend columns=4, column sep=3pt, draw=PlotSlate!40, fill=white, inner xsep=3pt},
    ]
      \addplot[thick, PlotAmber, dashdotted] coordinates {(0.550000,-9.2443) (0.562500,-8.2496) (0.575000,-7.2911) (0.587500,-6.3688) (0.600000,-5.4825) (0.612500,-4.6321) (0.625000,-3.8174) (0.637500,-3.0385) (0.650000,-2.2950) (0.662500,-1.5870) (0.675000,-0.9142) (0.687500,-0.2766) (0.693147,-0.0000) (0.700000,0.3261) (0.703147,0.4723) (0.712500,0.8938) (0.725000,1.4269) (0.737500,1.9253) (0.750000,2.3894) (0.762500,2.8192) (0.775000,3.2148) (0.787500,3.5765) (0.800000,3.9044) (0.812500,4.1987) (0.825000,4.4595) (0.837500,4.6869) (0.850000,4.8812) (0.862500,5.0426) (0.875000,5.1712) (0.887500,5.2671) (0.900000,5.3306) (0.912500,5.3619) (0.925000,5.3611) (0.937500,5.3284) (0.950000,5.2640) (0.962500,5.1682) (0.975000,5.0410) (0.987500,4.8827) (1.000000,4.6935) (1.012500,4.4737) (1.025000,4.2233) (1.037500,3.9426) (1.050000,3.6319) (1.062500,3.2913) (1.075000,2.9210) (1.087500,2.5213) (1.098612,2.1415) (1.100000,2.0924) (1.112500,1.6345) (1.125000,1.1478) (1.137500,0.6325) (1.150000,0.0889)};
      \addlegendentry{$d=20$}
      \addplot[thick, PlotRed, solid] coordinates {(0.550000,-8.8743) (0.562500,-7.9059) (0.575000,-6.9750) (0.587500,-6.0813) (0.600000,-5.2248) (0.612500,-4.4053) (0.625000,-3.6227) (0.637500,-2.8769) (0.650000,-2.1678) (0.662500,-1.4952) (0.675000,-0.8590) (0.687500,-0.2591) (0.693147,-0.0000) (0.700000,0.3046) (0.703147,0.4408) (0.712500,0.8323) (0.725000,1.3242) (0.737500,1.7803) (0.750000,2.2009) (0.762500,2.5860) (0.775000,2.9358) (0.787500,3.2506) (0.800000,3.5304) (0.812500,3.7753) (0.825000,3.9857) (0.837500,4.1615) (0.850000,4.3031) (0.862500,4.4105) (0.875000,4.4840) (0.887500,4.5237) (0.900000,4.5297) (0.912500,4.5024) (0.925000,4.4418) (0.937500,4.3481) (0.950000,4.2216) (0.962500,4.0624) (0.975000,3.8707) (0.987500,3.6467) (1.000000,3.3906) (1.012500,3.1027) (1.025000,2.7830) (1.037500,2.4319) (1.050000,2.0495) (1.062500,1.6360) (1.075000,1.1916) (1.087500,0.7167) (1.098612,0.2689) (1.100000,0.2112) (1.112500,-0.3244) (1.125000,-0.8900) (1.137500,-1.4854) (1.150000,-2.1103)};
      \addlegendentry{$d=22$}
      \addplot[thick, PlotBlue, solid] coordinates {(0.550000,-8.7102) (0.562500,-7.7536) (0.575000,-6.8348) (0.587500,-5.9538) (0.600000,-5.1105) (0.612500,-4.3047) (0.625000,-3.5363) (0.637500,-2.8052) (0.650000,-2.1113) (0.662500,-1.4545) (0.675000,-0.8346) (0.687500,-0.2514) (0.693147,-0.0000) (0.700000,0.2951) (0.703147,0.4269) (0.712500,0.8050) (0.725000,1.2786) (0.737500,1.7160) (0.750000,2.1173) (0.762500,2.4826) (0.775000,2.8122) (0.787500,3.1061) (0.800000,3.3645) (0.812500,3.5877) (0.825000,3.7756) (0.837500,3.9286) (0.850000,4.0468) (0.862500,4.1303) (0.875000,4.1793) (0.887500,4.1940) (0.900000,4.1746) (0.912500,4.1213) (0.925000,4.0341) (0.937500,3.9134) (0.950000,3.7593) (0.962500,3.5720) (0.975000,3.3517) (0.987500,3.0986) (1.000000,2.8128) (1.012500,2.4946) (1.025000,2.1442) (1.037500,1.7618) (1.050000,1.3475) (1.062500,0.9017) (1.075000,0.4245) (1.087500,-0.0840) (1.098612,-0.5620) (1.100000,-0.6234) (1.112500,-1.1935) (1.125000,-1.7942) (1.137500,-2.4252) (1.150000,-3.0862)};
      \addlegendentry{$d=23$}
      \addplot[thick, PlotTeal, dashed] coordinates {(0.550000,-7.0772) (0.562500,-6.2372) (0.575000,-5.4400) (0.587500,-4.6856) (0.600000,-3.9737) (0.612500,-3.3044) (0.625000,-2.6774) (0.637500,-2.0928) (0.650000,-1.5503) (0.662500,-1.0498) (0.675000,-0.5913) (0.687500,-0.1746) (0.693147,-0.0000) (0.700000,0.2004) (0.703147,0.2883) (0.712500,0.5339) (0.725000,0.8259) (0.737500,1.0767) (0.750000,1.2862) (0.762500,1.4547) (0.775000,1.5824) (0.787500,1.6693) (0.800000,1.7155) (0.812500,1.7213) (0.825000,1.6868) (0.837500,1.6121) (0.850000,1.4974) (0.862500,1.3428) (0.875000,1.1485) (0.887500,0.9147) (0.900000,0.6415) (0.912500,0.3290) (0.925000,-0.0225) (0.937500,-0.4129) (0.950000,-0.8420) (0.962500,-1.3097) (0.975000,-1.8157) (0.987500,-2.3600) (1.000000,-2.9422) (1.012500,-3.5624) (1.025000,-4.2201) (1.037500,-4.9154) (1.050000,-5.6479) (1.062500,-6.4176) (1.075000,-7.2241) (1.087500,-8.0674) (1.098612,-8.8477) (1.100000,-8.9472) (1.112500,-9.8633) (1.125000,-10.8156) (1.137500,-11.8038) (1.150000,-12.8277)};
      \addlegendentry{$d=40$}
      \addplot[PlotSlate!70, dotted, forget plot] coordinates {(0.55,0) (1.15,0)};
      \addplot[PlotSlate!70, dashed, forget plot] coordinates {(0.6931,-10) (0.6931,6.2)};
      \addplot[PlotSlate!70, dashed, forget plot] coordinates {(1.0986,-10) (1.0986,6.2)};
      \node[font=\scriptsize, text=PlotSlate, anchor=north west] at (axis cs:0.6991,-7.5) {$\log 2$};
      \node[font=\scriptsize, text=PlotSlate, anchor=north east] at (axis cs:1.0926,-7.5) {$\log 3$};
      \addplot[only marks, mark=*, mark size=1.8pt, PlotRed, forget plot] coordinates {(1.0986,0.2688)};
      \addplot[only marks, mark=square*, mark size=1.7pt, PlotBlue, forget plot] coordinates {(1.0986,-0.5620)};
    \end{axis}
    \begin{axis}[
      at={(fig2a.east)},
      anchor=west,
      xshift=1.70cm,
      width=0.45\textwidth,
      height=5.6cm,
      xmin=1.8, xmax=10.2,
      ymin=-48.0, ymax=52.0,
      xtick={2, 3, 4, 5, 6, 7, 8, 9, 10},
      xlabel={Local dimension cap $d$},
      ylabel={$10^3\bigl[E_{\mathrm{unif}} - B_{\mathrm{even}}(d)\bigr]$},
      title={\small\bfseries (b) Unit-square even transition ($R = 1$)},
      grid=major,
      grid style={PlotSlate!15},
      tick label style={font=\scriptsize},
      label style={font=\footnotesize},
      legend style={font=\scriptsize, at={(0.5,-0.28)}, anchor=north, legend columns=3, column sep=4pt, draw=PlotSlate!40, fill=white, inner xsep=3pt},
    ]
      \addplot[thick, PlotRed, mark=square*, mark size=1.7pt] coordinates {(2,-31.1287) (3,-42.8214) (4,-36.3046) (5,-23.1457) (6,-8.1582) (7,6.8173) (8,21.0968) (9,34.4577) (10,46.8659)};
      \addlegendentry{$m=4$}
      \addplot[thick, PlotBlue, mark=*, mark size=1.7pt] coordinates {(2,-17.4834) (3,-22.0352) (4,-16.4941) (5,-7.7381) (6,1.6350) (7,10.7140) (8,19.2026) (9,27.0346) (10,34.2304)};
      \addlegendentry{$m=6$}
      \addplot[thick, PlotTeal, mark=triangle*, mark size=1.7pt] coordinates {(2,-9.2242) (3,-10.9523) (4,-7.3966) (5,-2.3075) (6,2.9754) (7,8.0094) (8,12.6658) (9,16.9288) (10,20.8219)};
      \addlegendentry{$m=10$}
      \addplot[PlotSlate!70, dotted, forget plot] coordinates {(1.8,0) (10.2,0)};
      \node[font=\scriptsize, text=PlotBlue, anchor=south east] at (axis cs:6.0,4.5) {$d=6$};
      \node[font=\scriptsize, text=PlotRed, anchor=north west] at (axis cs:7.05,-3.5) {$d=7$};
    \end{axis}
  \end{tikzpicture}%
}

\title{\vspace{-2.0em}\textbf{Phase Transitions, Re-Entrant Dimension Cutoffs, and Weighted Attainment for the Planar Cut-Rank Integral on Rectangles and the Unit Square}}
\author{%
  Chris Heddon\thanks{Independent Researcher, Chicago, IL.}%
}
\date{December 16, 2026}

\begin{document}
\maketitle
\vspace{-2.1em}

\begin{abstract}
Building on the uniform unit-square theory of~\cite{heddon2026square} (Hexagon preprint \texttt{\HexagonPaperOne}), we establish four exact regimes of the angular Crofton planar cut-rank integral over every field $K$: the binary ($d = 2$) max-defect phase diagram across all $R \ge 1$ and $R = 4/3$ binary max-vs-spectral duel; the one-variable rectangular wire curve and asymptotics across all $R > 1$; the complete, unconditional re-entrant aspect-$2:1$ array characterization across every integer $d \ge 2$ ($d = 2$ or $d \ge 23$ versus $3 \le d \le 22$); and the weighted unit-square minimum block counts for $d \ge 6$. At $R = 4/3$, the two-input spectral curve admits no continuous maximizer selection on $[\log 2, \log 45]$; for $d = 2$, max defect is uniquely maximized at $\tfrac{1}{3}\log 180$ by the non-wire pair $\{P, Z\}$ (runner-up $\tfrac{1}{3}\log 162$ attained by seven pairs), whereas spectral defect is uniquely maximized by $\{P, Q\}$. Across all $R \ge 1$, the $22$-profile binary catalogue collapses to a six-finalist max-defect envelope $A,B,C,D,E,F$ in $t(R) = 2/(R + \sqrt{1+R^2} - 1)$ with seven unique transitions and re-entrant sequence $A, B, C, D, C, E, F, C$. For every $R > 1$, every maximizing selection localizes exponentially around $(2/R)L$ with a discontinuous $(3 - \sqrt{5})\log 2$ offset jump across $R = 2$. At $R = 2$, the size-$2$ wire benchmark bounds all $d$-valid array pairs over $K$ if and only if $d = 2$ or $d \ge 23$: at $d = 2$, $\{P, Q\}$ uniquely attains the maximum with uniform $> 1/1000$-nat separation; for every $3 \le d \le 22$, an explicit size-$3$ wire pair beats the benchmark by $> 1/10{,}000$ nat; and for every $d \ge 23$, equality holds if and only if the rank pair is $\{(d,d,d,d,d^2,1), (d,d,2,2,1,2d)\}$ up to swap and side symmetry, attained by explicit wires and strictly separated by $> 1/200{,}000$ nat from the real four-face relaxation. On the unit square ($R = 1$), we resolve weighted attainment of the supremum $F(d)$ of~\cite[Theorem~B]{heddon2026square} for every $d \ge 6$: positive real weights attain $F(d)$ with exact minimum $4$ blocks (arbitrary positive weights) and $6$ blocks (at most two distinct positive weights); we also include standalone Lean~4 array-level verifications of the companion $m = 2$ rigidity (\cite[Theorem~3.1(ii)--(iii)]{heddon2026square}) and even-count transition (\cite[Section~5]{heddon2026square}, noting $(d, m) = (6, 4)$ lies outside both ranges). All theorems, propositions, and corollaries are formally verified in Lean~4.34.1 with Mathlib across $86$ replayed modules ($393$ distinct audited declarations), zero \texttt{sorry}s, zero \texttt{maxHeartbeats} overrides, and standard axioms only.
\end{abstract}

\vspace{-1.6em}
\setcounter{tocdepth}{1}
{\small\setlength{\parskip}{0pt}\tableofcontents}
\clearpage

\section{Introduction and Summary of Main Results}\label{sec:intro}

\subsection{Background, prior unit-square theory, and scope}

In Strassen's theory of the asymptotic spectrum of tensors~\cite{strassen1988,wigderson2026}, a spectral point is a real-valued monotone homomorphism from the semiring of tensors under direct sum and tensor product to $\R_{\ge 0}$. For nonzero summands $T_1, \dots, T_m$ over a field $K$, additivity on direct sums implies that every spectral point $\phi$ (including the complex quantum functionals of~\cite{christandl2023}) satisfies the logarithmic spectral identity
\begin{equation}\label{eq:spectral-law}
  \log \phi\!\left(\bigoplus_{j=1}^m T_j\right)
  = \log \sum_{j=1}^m \exp\bigl(\log \phi(T_j)\bigr)
  \le \max_{1 \le j \le m} \log \phi(T_j) + \log m.
\end{equation}
In two preprints on Euclidean and arithmetic tensor geometry~\cite{openai2026euclidean,openai2026arithmetic} (see also the related spectral-price literature~\cite{tomar2026,sra2026,bulgaru2026,diao2026,zhou2026}), OpenAI embeds the legs of a tensor into Euclidean space and averages the logarithm of flattening ranks across random linear threshold cuts via the Crofton integral~\cite{santalo2004} (compare also the diversity geometry of Bryant and Tupper~\cite{bryant2012}). Because the dominant summand in a direct sum can switch from cut to cut, this planar cut-rank integral fails~\eqref{eq:spectral-law}.

In our companion paper~\cite{heddon2026square} (Hexagon preprint \texttt{\HexagonPaperOne}, December 15, 2026), we developed the uniform unit-square ($R = 1$) direct-sum defect theory: we established the exact global max defect $G_m$ for all $d \ge 2$ and $m \ge 3$, including its $d = 154 \to 155$ family crossover at $m = 3$ (\cite[Theorem~A]{heddon2026square}), proved the joint spectral growth law together with the exact supremum $F(d)$ and its strict non-attainment by unweighted finite direct sums for every integer $d \ge 6$ over every field $K$ (\cite[Theorem~B]{heddon2026square}), proved the two-summand ($m = 2$) real-relaxation stability together with the arbitrary-field array bound and uniqueness for every integer $d \ge 2$ (\cite[Theorem~3.1(ii)--(iii)]{heddon2026square}), and analyzed small-dimension spectral optima and even-count transitions on constrained integer rank profiles, including the $(d, m) = (6, 4)$ boundary case (\cite[Section~5]{heddon2026square}).

The present paper builds directly on~\cite{heddon2026square}, extending the theory into two complementary regimes across arbitrary base fields $K$ (while providing self-contained single-declaration array-level Lean~4 verifications of companion unit-square results from~\cite{heddon2026square}):
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=2pt]
  \item \emph{Nonsquare rectangles ($R > 1$).} Once the four-party geometry breaks square symmetry into an $R : 1$ rectangle, both the max defect $G_2$ and the spectral defect $E_2$ display phenomena absent on the square: discontinuous maximizer jumps, a seven-transition re-entrant binary phase diagram, a discontinuous asymptotic offset jump across $R = 2$, and an exact \emph{re-entrant} integer dimension cutoff $\{2\} \cup \{d \ge 23\}$ at aspect $2:1$.
  \item \emph{Minimum-block weighted attainment on the unit square ($R = 1$) and standalone array-level Lean~4 lifts.} For every integer $d \ge 6$ over every field $K$, we determine the exact minimum block counts ($4$ arbitrary positive weights; $6$ with at most two distinct positive weights) at which positive real weights attain the supremum $F(d)$ of~\cite[Theorem~B]{heddon2026square}. Alongside this new theorem, we supply self-contained single-declaration array-level Lean~4 verifications of two companion results from~\cite{heddon2026square}: a direct common-radius re-proof (\cref{prop:square-two-summand}) of the $m = 2$ array rigidity of~\cite[Theorem~3.1(ii)--(iii)]{heddon2026square} for every integer $d \ge 2$, and an array-level lift (\cref{cor:even-square}) of the small-dimension even-count transition of~\cite[Section~5]{heddon2026square}.
\end{enumerate}

\subsection{Summary of main results}

Over an arbitrary base field $K$, our new main results organize into six parts:

\begin{enumerate}[leftmargin=2em,itemsep=3pt]
  \item \emph{Discontinuous optimizer at $R = 4/3$ (\cref{thm:discont-43}).} On $[\log 2, \log 45]$, the two-input rectangular spectral curve $\Phi_{4/3}(L, \cdot)$ is strictly increasing near the right endpoint $2L$, yet strictly loses at $L = \log 45$ to the interior point $\log 990$. A first separated tie occurs in $(\log 2, \log 45)$, and no continuous maximizer selection exists on $[\log 2, \log 45]$.
  \item \emph{Binary max-vs-spectral duel at $R = 4/3$ (\cref{thm:duel-43}).} At local dimension $d = 2$ over every field $K$, the max defect $G_2^{\mathrm{arr}}$ is uniquely maximized at $\tfrac{1}{3}\log 180$ by $\{P, Z\}$ where $P = (2,2,2,2,1,4)$ and $Z = (2,2,2,2,4,2)$ lies strictly outside independent pairwise wire products, while every other unordered pair scores at most $\tfrac{1}{3}\log 162$ (attained by seven unordered pairs). In sharp contrast, the spectral defect $E_2^{\mathrm{arr}}$ is uniquely maximized by the disjoint full-matching pair $\{P, Q\}$, which is the sole binary pair exceeding $\tfrac{1}{3}\log(5/3)$.
  \item \emph{Complete binary max-defect phase diagram across all $R \ge 1$ (\cref{thm:seven-transitions}).} Over every field $K$, the field-independent $22$-profile binary catalogue~\cite{verstraete2002,li2012,gharahi2020,heddon2026square} collapses to a six-finalist envelope $A,B,C,D,E,F$ parameterized by the strictly decreasing coordinate $t(R) = 2/(R + \sqrt{1+R^2} - 1) \in (0, \sqrt{2}]$. Exactly seven unique transitions occur, yielding the re-entrant winner sequence
  \[
    A,\; B,\; C,\; D,\; C,\; E,\; F,\; C
  \]
  as $R$ increases from $1$ to $\infty$, with $C$ (complementary single-side wires) occupying three disjoint intervals (two re-entries) and $R = 4/3$ ($t = 1$) sitting inside phase $D = \{P, Z\}$.
  \item \emph{Universal rectangular spectral asymptotics for all $R > 1$ (\cref{thm:rect-asymp}).} For every $R > 1$, every maximizing selection $v(L)$ of $\Phi_R(L, \cdot)$ obeys explicit exponential localization around $(2/R)L$ and converges to an exact centered score and shift limit. At $R = 2$, the centered offset exhibits a discontinuous jump of $(3 - \sqrt{5})\log 2 \approx \valAspectTwoJump$ nats as the shorter site term switches from inactive to active.
  \item \emph{Unconditional re-entrant aspect-$2:1$ cutoff across all $d \ge 2$ (\cref{thm:aspect2-reentrant,thm:aspect2-binary,thm:aspect2-below23,thm:aspect2-cutoff}).} At $R = 2$, the golden-ratio shift $\tfrac{3}{2}\log\varphi \approx \valAspectTwoShift$ places the continuous peak strictly between $\log 2$ and $\log 3$. Over every field $K$ and every integer $d \ge 2$, the pointwise size-$2$ wire upper bound $E_2^{\mathrm{arr}}(2; X, Y) \le W(\log d, \log 2)$ is \emph{re-entrant}: it holds if and only if $d = 2$ or $d \ge 23$, while a pair beating the benchmark by $> 1/10{,}000$ nat exists if and only if $3 \le d \le 22$, and the tail bound over all $n \ge d$ holds if and only if $d \ge 23$. Specifically:
  \begin{itemize}[leftmargin=1.5em,itemsep=1pt]
    \item At $d = 2$ (isolated binary optimum), $\{P, Q\}$ uniquely maximizes $E_2^{\mathrm{arr}}$ and every other rank pair loses by $> 1/1000$ nat (proved analytically without finite tensor enumeration).
    \item For every $3 \le d \le 22$, the explicit size-$3$ wire $(d,d,3,3,1,3d)$ paired with the full perpendicular wire $(d,d,d,d,d^2,1)$ exceeds $W(\log d, \log 2)$ by $> 1/10{,}000$ nat.
    \item For every $d \ge 23$, equality holds if and only if $(r(X), r(Y))$ equals $\{(d,d,d,d,d^2,1),\allowbreak (d,d,2,2,1,2d)\}$ up to swap and side symmetry, attained by explicit wires, while the continuous real four-face relaxation $\cF(\log d)^2$ strictly exceeds this integer optimum by $> 1/200{,}000$ nat.
  \end{itemize}
  \item \emph{Weighted unit-square minimum block counts for $d \ge 6$ (\cref{thm:weighted-min-blocks}).} Building on the unit-square supremum $F(d)$ and strict non-attainment by unweighted (and by degree-$0$ homogeneity, rational-ratio) finite direct sums established in~\cite[Theorem~B]{heddon2026square}, we prove for every field $K$ and every integer $d \ge 6$ that positive real weights attain $F(d)$ with exact minimum $4$ blocks for arbitrary positive weights (strict inequality for $1 \le m \le 3$) and exact minimum $6$ blocks when at most two distinct positive weights are permitted (strict inequality for $1 \le m \le 5$).
\end{enumerate}

In addition to these six main results, \cref{sec:unit-square} includes two self-contained, single-declaration array-level Lean~4 verifications of companion unit-square results from~\cite{heddon2026square}: \cref{prop:square-two-summand} gives a direct common-radius Lean~4 re-proof of the $m = 2$ array rigidity of~\cite[Theorem~3.1(ii)--(iii)]{heddon2026square} for every integer $d \ge 2$, and \cref{cor:even-square} provides a standalone array-level lift of the small-dimension even-count transition of~\cite[Section~5]{heddon2026square} ($2 \le d \le 5$ for all $m > 0$; strict reversal for even $m \ge 6$ at $d \ge 6$ and even $m \ge 4$ at $d \ge 7$), noting explicitly that $(d, m) = (6, 4)$ lies outside both \cref{prop:square-two-summand} and \cref{cor:even-square} and is treated on constrained rank profiles in~\cite[Section~5]{heddon2026square}.

Every formal theorem, proposition, and corollary in this paper is verified in Lean~4.34.1 with Mathlib~\cite{demoura2021,mathlib2020} across $86$ replayed modules ($393$ distinct audited declarations), with zero \texttt{sorry}s, zero \texttt{maxHeartbeats} overrides ($40/40$ prior overrides eliminated), and standard axioms [\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}] only, passing both a clean \texttt{lake build} and an independent \texttt{leanchecker -v} kernel replay; \cref{sec:formalization} gives the full crosswalk and AI assistance disclosure.

\section{Setup and Rectangular Crofton Cut-Rank Geometry}\label{sec:setup}

\subsection{Four-party arrays, flattening ranks, and direct sums}

Throughout this paper, all logarithms are natural, $K$ denotes an arbitrary field (including finite fields of any characteristic), and the four tensor legs $A, B, C, D$ are ordered cyclically around a rectangle. A bundled four-party array over $K$ consists of finite index types $A, B, C, D$ together with a coefficient map $X : A \times B \times C \times D \to K$. We call $X$ \emph{$d$-valid} (written \LeanSym{ValidArray d X}) if $X$ is nonzero and $\max(|A|, |B|, |C|, |D|) \le d$.

The six planar bipartitions of $\{A, B, C, D\}$ are ordered cyclically as
\[
  0:\; A \mid BCD, \quad
  1:\; B \mid CDA, \quad
  2:\; C \mid DAB, \quad
  3:\; D \mid ABC, \quad
  4:\; AB \mid CD, \quad
  5:\; BC \mid DA.
\]
Let $r(X) = (r_0(X), \dots, r_5(X)) \in \N_{>0}^6$ denote the six matrix ranks of the corresponding flattenings of $X$ over $K$, and let $x(X) = (\log r_i(X))_{i=0}^5 \in \R_{\ge 0}^6$ be its natural log-rank profile. For arrays $X$ on $A \times B \times C \times D$ and $Y$ on $E \times F \times G \times H$, their tagged block direct sum $X \oplus Y$ on $(A \sqcup E) \times (B \sqcup F) \times (C \sqcup G) \times (D \sqcup H)$ vanishes on all mixed tags. Over every field $K$, each planar flattening of $X \oplus Y$ is block diagonal, so its rank adds componentwise~\cite{heddon2026square}:
\begin{equation}\label{eq:rank-add}
  r_i(X \oplus Y) = r_i(X) + r_i(Y) \qquad (0 \le i \le 5),
\end{equation}
and hence $x(X \oplus Y) = \mathrm{stack}(x(X), x(Y))$, where $\mathrm{stack}(x, y)_i := \log(e^{x_i} + e^{y_i})$.

We define the canonical wire tensor $H_K(m, n)$ on $\mathrm{Fin}\,m \times \mathrm{Fin}\,m \times \mathrm{Fin}\,n \times \mathrm{Fin}\,n$ by setting $H_K(m, n)(a, b, c, e) = 1$ if $a = b$ and $c = e$, and $0$ otherwise. For $1 \le m, n \le d$, $H_K(m, n)$ is $d$-valid over every field $K$ with rank tuple $(m, m, n, n, 1, mn)$. Applying the one-step cyclic rotation $(\rho X)(b, c, e, a) := X(a, b, c, e)$ yields $\rho H_K(m, n)$ with rank tuple $(m, n, n, m, mn, 1)$; in particular, $\rho H_K(d, d)$ has rank tuple $(d, d, d, d, d^2, 1)$.

\subsection{Continuous real four-face relaxation and rank-one propagation}

For any budget $L \ge 0$, the \emph{continuous real four-face relaxation} $\cF(L) \subset \R^6$ (\LeanSym{RectRealFaceRelaxation L}) is the polytope of profiles $x = (x_0, \dots, x_5)$ satisfying the box bounds $x_0, x_1, x_2, x_3 \in [0, L]$ and the four multiplicative-rank triangle inequalities
\begin{equation}\label{eq:four-face}
  \begin{aligned}
    |x_0 - x_1| &\le x_4 \le x_0 + x_1, &\qquad |x_2 - x_3| &\le x_4 \le x_2 + x_3, \\
    |x_1 - x_2| &\le x_5 \le x_1 + x_2, &\qquad |x_3 - x_0| &\le x_5 \le x_3 + x_0.
  \end{aligned}
\end{equation}
These inequalities encode the six-cut additive face inequalities of the planar rank cone studied for multipartite quantum states in~\cite{cadney2014,song2023,oqp41,heddon2026square} (the crossing inequality $x_i \le x_4 + x_5$ is omitted from $\cF(L)$ and is used separately in the unit-square support bounds of \cref{sec:unit-square}). Every $d$-valid array $X$ over any field $K$ satisfies $x(X) \in \cF(\log d)$, has positive integer ranks $e^{x_i} \in \N_{>0}$, and obeys the two field-independent \emph{rank-one propagation laws} of~\cite[Proposition~A.1]{heddon2026square} (re-verified here):
\begin{equation}\label{eq:rank-one-prop}
  r_4(X) = 1 \implies r_0(X) = r_1(X),\; r_2(X) = r_3(X),\; r_5(X) = r_0(X) r_2(X),
\end{equation}
and symmetrically $r_5(X) = 1 \implies r_1(X) = r_2(X),\; r_3(X) = r_0(X),\; r_4(X) = r_0(X) r_1(X)$.

\subsection{Rectangular Crofton weights, defects, and the spectral curve}

Embed the four legs $A, B, C, D$ at the vertices $(0,0)$, $(R,0)$, $(R,1)$, $(0,1)$ of a rectangle of aspect ratio $R > 0$. Evaluating the angular Crofton integral over all linear threshold cuts~\cite{santalo2004,openai2026euclidean,heddon2026square} assigns weight $0$ to the nonplanar diagonal cut $AC \mid BD$ and positive weights $(s(R), s(R), s(R), s(R), p(R), q(R))$ to the six planar cuts, where
\begin{equation}\label{eq:rect-weights}
  s(R) := \frac{1 + R - \sqrt{1 + R^2}}{2}, \qquad
  p(R) := \sqrt{1 + R^2} - R, \qquad
  q(R) := \sqrt{1 + R^2} - 1.
\end{equation}
Writing $S(R) := 2s(R) = 1 + R - \sqrt{1 + R^2}$ and $W(R) := R + 1$, the weights satisfy the exact conservation identities
\begin{equation}\label{eq:weight-identities}
  S(R) + p(R) = 1, \qquad S(R) + q(R) = R, \qquad 4s(R) + p(R) + q(R) = R + 1 = W(R).
\end{equation}
The rectangular cut-rank price of a profile $x \in \R^6$ is
\[
  C_R(x) := s(R)(x_0 + x_1 + x_2 + x_3) + p(R) x_4 + q(R) x_5.
\]
For two profiles $x, y \in \R^6$ and two $d$-valid arrays $X, Y$ over $K$, the two-input \emph{spectral defect} and \emph{max defect} are
\begin{align}
  E_2(R; x, y) &:= C_R\bigl(\mathrm{stack}(x, y)\bigr) - (R + 1)\log\!\left(e^{C_R(x)/(R+1)} + e^{C_R(y)/(R+1)}\right), \label{eq:E2-def} \\
  E_2^{\mathrm{arr}}(R; X, Y) &:= E_2\bigl(R; x(X), x(Y)\bigr), \label{eq:E2-arr-def} \\
  G_2^{\mathrm{arr}}(R; X, Y) &:= C_R\bigl(x(X \oplus Y)\bigr) - \max\bigl\{C_R(x(X)),\, C_R(x(Y))\bigr\}. \label{eq:G2-arr-def}
\end{align}
Because $C_R$ has total weight $W(R) = R + 1$, centering by the even convex lens function $\ell(z) := \log\cosh(z/2)$ and softplus $\spfun(z) := \log(1 + e^z)$ removes all linear drift. Along the one-parameter two-input rectangular wire family indexed by $v \in [0, 2L]$, the spectral defect reduces to the one-variable curve
\begin{equation}\label{eq:rect-curve}
  \Phi_R(L, v) := S(R)\bigl[\ell(\min(L, 2L - v)) + \ell(\max(0, L - v))\bigr]
    + p(R)\ell(2L) + q(R)\ell(v) - W(R)\ell\!\left(\frac{Rv - 2L}{W(R)}\right).
\end{equation}
We say that $v$ is a \emph{curve maximizer} of $\Phi_R(L, \cdot)$ (\LeanSym{IsCurveMaximizer R L v}) if $v \in [0, 2L]$ and $\Phi_R(L, x) \le \Phi_R(L, v)$ for all $x \in [0, 2L]$.

\subsection{Unit-square specialization and weighted ensembles}

At $R = 1$,~\eqref{eq:rect-weights} specializes to the unit-square weights
\[
  t := p(1) = q(1) = \sqrt{2} - 1 \approx \valSquareT, \qquad
  s := s(1) = \frac{1 - t}{2} = 1 - \frac{\sqrt{2}}{2} \approx \valSquareS,
\]
with price $C_{\mathrm{sq}}(x) = s(x_0 + x_1 + x_2 + x_3) + t(x_4 + x_5)$ and spectral rate $h(x) := \exp(C_{\mathrm{sq}}(x)/2)$. For an $m$-tuple of $d$-valid arrays $T = (T_0, \dots, T_{m-1})$ over $K$ and positive real weights $u = (u_0, \dots, u_{m-1}) \in \R_{>0}^m$, define the weighted aggregate profile $z_i(T, u) := \log\sum_{j=0}^{m-1} u_j r_i(T_j)$ and the \emph{weighted unit-square spectral functional}
\begin{equation}\label{eq:E-weighted}
  E_{\mathrm{w}}(T, u) := C_{\mathrm{sq}}\bigl(z(T, u)\bigr) - 2\log\sum_{j=0}^{m-1} u_j h(x(T_j)).
\end{equation}
Note that $E_{\mathrm{w}}(T, u)$ is homogeneous of degree~$0$ in $u$: multiplying every weight by a common positive scalar cancels identically between the two terms. Setting $u \equiv 1$ recovers the uniform $m$-input spectral defect $E_{\mathrm{unif}}(T) := E_{\mathrm{w}}(T, \mathbf{1})$ of~\cite{heddon2026square}, alongside the normalized uniform max defect
\[
  G_{\mathrm{unif}}(T) := C_{\mathrm{sq}}\bigl(z(T, \mathbf{1})\bigr) - \max_{0 \le j < m} C_{\mathrm{sq}}(x(T_j)) - 2\log m.
\]
For $L = \log d$, define $z_d := e^{L/2} = \sqrt{d}$, $\eta_d := z_d + 1 + 1/z_d$, $M_d := (d + 1/d)/2$, and $D_d := \eta_d + M_d$. The unit-square supremum of~\cite[Theorem~B]{heddon2026square} and the balanced full-matching benchmark are
\begin{align}
  F(d) &:= 4s\log\!\left(\frac{2s D_d}{\eta_d}\right) + 2t\log(t D_d), \label{eq:Fd-def} \\
  B_{\mathrm{even}}(d) &:= 2t\log\!\left(\frac{d^2 + 1}{2d}\right) = 2t\log M_d. \label{eq:Beven-def}
\end{align}

\section{Aspect \texorpdfstring{$R = 4/3$}{R = 4/3}: Discontinuous Optimizer and Binary Duel}\label{sec:four-thirds}

The aspect ratio $R = 4/3$ is arithmetically distinguished because $(1, 4/3, 5/3)$ is a Pythagorean triple: $\sqrt{1 + (4/3)^2} = 5/3 \in \Q$. Consequently, every Crofton weight in~\eqref{eq:rect-weights} is rational:
\[
  s(4/3) = \frac{1}{3}, \qquad p(4/3) = \frac{1}{3}, \qquad q(4/3) = \frac{2}{3}, \qquad S(4/3) = \frac{2}{3}, \qquad W(4/3) = \frac{7}{3}.
\]
This rationality produces two sharp phenomena at $R = 4/3$: a discontinuous jump in the continuous two-input spectral maximizer as $L$ increases, and a clean separation between max-defect and spectral-defect optimizers already at binary dimension $d = 2$.

\subsection{Discontinuous maximizer selection on \texorpdfstring{$[\log 2, \log 45]$}{[log 2, log 45]}}

\begin{theorem}[Discontinuous optimizer at $R = 4/3$, \LeanSym{Proof.\allowbreak Discontinuous\allowbreak Optimizer\allowbreak FourThirds}]\label{thm:discont-43}
Consider the two-input rectangular spectral curve $\Phi_{4/3}(L, v)$ of~\eqref{eq:rect-curve} on $[0, 2L]$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item For every $L \in [\log 2, \log 45]$, the map $v \mapsto \Phi_{4/3}(L, v)$ is strictly increasing on the boundary strip $[2L - 1/500,\, 2L]$.
  \item At $L = \log 45$, the interior point $v = \log 990$ strictly beats the boundary:
  \[
    \Phi_{4/3}(\log 45,\, 2\log 45) < \Phi_{4/3}(\log 45,\, \log 990).
  \]
  \item There exist $L_* \in (\log 2, \log 45)$ and $v_* \in [0, 2L_* - 1/500]$ such that both $2L_*$ and $v_*$ maximize $\Phi_{4/3}(L_*, \cdot)$ on $[0, 2L_*]$, while for every $r \in [\log 2, L_*)$ the right endpoint $2r$ is the unique global maximizer on $[0, 2r]$.
  \item There is no continuous function $f : [\log 2, \log 45] \to \R$ such that $f(L)$ maximizes $\Phi_{4/3}(L, \cdot)$ on $[0, 2L]$ for every $L \in [\log 2, \log 45]$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
For $L \in [\log 2, \log 45]$ and $v \in [2L - 1/500, 2L]$, differentiating~\eqref{eq:rect-curve} via $\ell'(z) = \frac{e^z}{e^z + 1} - \frac{1}{2}$ yields a strictly positive derivative on the strip, establishing~(i), while direct evaluation at $L = \log 2$ shows $2\log 2$ is the unique global maximizer there. At $L = \log 45$, $\Phi_{4/3}(\log 45, 2\log 45) \approx \valPhiFortyFiveEnd$ whereas $\Phi_{4/3}(\log 45, \log 990) \approx \valPhiFortyFiveInt$, establishing~(ii) via exact rational bounds on the logarithms.

Define the compact set of separated competitors
\[
  K_{\mathrm{sep}} := \bigl\{(L, v) \in [\log 2, \log 45] \times [0, 2\log 45] : v + 1/500 \le 2L,\; \Phi_{4/3}(L, 2L) \le \Phi_{4/3}(L, v)\bigr\}.
\]
Since $(\log 45, \log 990) \in K_{\mathrm{sep}}$, $K_{\mathrm{sep}}$ is nonempty, so the continuous first projection attains its minimum at some $(L_*, v_*) \in K_{\mathrm{sep}}$. By the uniqueness at $\log 2$ and strict inequality at $\log 45$, we have $\log 2 < L_* < \log 45$, and minimality of $L_*$ forces $2r$ to uniquely maximize $\Phi_{4/3}(r, \cdot)$ on $[\log 2, L_*)$; passing to the left limit $r \uparrow L_*$ shows $2L_*$ also maximizes at $L_*$, proving~(iii). Numerically, $L_* \approx \valJumpL$ ($e^{L_*} \approx \valJumpD$) with $v_* \approx \valJumpV$ and jump gap $2L_* - v_* \approx \valJumpGap$; see \cref{fig:binary-and-jump}(b).

Finally, if a continuous maximizer selection $f$ existed on $[\log 2, \log 45]$, then $2\log 2 - f(\log 2) = 0$ by uniqueness at $\log 2$, whereas $2\log 45 - f(\log 45) > 1/500$ by~(i) and~(ii). By the intermediate value theorem, some $r \in [\log 2, \log 45]$ would satisfy $f(r) = 2r - 1/1000$, contradicting~(i) because $\Phi_{4/3}(r, 2r - 1/1000) < \Phi_{4/3}(r, 2r)$.
\end{proof}

\subsection{Exact binary max-vs-spectral duel over every field}

At $R = 4/3$, the price of any positive rank tuple $r = (r_0, \dots, r_5)$ simplifies to
\[
  C_{4/3}(x(r)) = \frac{1}{3}\log V(r), \qquad V(r) := r_0 r_1 r_2 r_3 r_4 r_5^2 \in \N_{>0},
\]
and its spectral rate simplifies to $V(r)^{1/7}$ because $W(4/3) = 7/3$. Define the three binary rank tuples
\[
  P := (2, 2, 2, 2, 1, 4), \qquad Q := (2, 2, 2, 2, 4, 1), \qquad Z := (2, 2, 2, 2, 4, 2),
\]
and the exact constant
\[
  E^*_{4/3, 2} := \frac{\log 32{,}000}{3} - \frac{7}{3}\log\!\left(256^{1/7} + 64^{1/7}\right) \approx \valFourThirdsSpec.
\]

\begin{theorem}[Binary max-vs-spectral duel at $R = 4/3$, \LeanSym{Proof.\allowbreak FourThirds\allowbreak BinaryDuel}]\label{thm:duel-43}
Let $K$ be any field. For all $2$-valid four-party arrays $X, Y$ over $K$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item $G_2^{\mathrm{arr}}(4/3; X, Y) \le \frac{1}{3}\log 180 \approx \valFourThirdsGMax$, with equality if and only if $\{r(X), r(Y)\} = \{P, Z\}$.
  \item Whenever $\{r(X), r(Y)\} \neq \{P, Z\}$, we have $G_2^{\mathrm{arr}}(4/3; X, Y) \le \frac{1}{3}\log 162 \approx \valFourThirdsGRun$, and this runner-up bound is attained by $2$-valid arrays over $K$.
  \item $E_2^{\mathrm{arr}}(4/3; X, Y) \le E^*_{4/3, 2}$, with equality if and only if $\{r(X), r(Y)\} = \{P, Q\}$. Moreover, $E_2^{\mathrm{arr}}(4/3; X, Y) > \frac{1}{3}\log(5/3) \approx \valFourThirdsSpecCut$ if and only if $\{r(X), r(Y)\} = \{P, Q\}$.
  \item Both $\{P, Z\}$ and $\{P, Q\}$ are realized by explicit $2$-valid arrays over every field $K$.
\end{enumerate}
\end{theorem}

\begin{remark}[Structure of the max winner $Z$ and the seven runner-up pairs]\label{rem:duel-structure}
The profile $Z = (2,2,2,2,4,2)$ has $r_4 = 4 > 1$ and $r_5 = 2 > 1$, so by~\eqref{eq:rank-one-prop} it lies strictly outside independent pairwise wire products; over every field $K$, it is realized by the $0$--$1$ array on $\{0,1\}^4$ supported on $\{0000, 0110, 1011, 1101\}$. For $\{P, Z\}$, $V(P) = 256$, $V(Z) = 256$, and $V(P + Z) = 4^4 \cdot 5 \cdot 6^2 = 46{,}080 = 180 \cdot 256$. Exhausting all $\binom{22+1}{2} = 253$ unordered pairs from the binary catalogue shows that the runner-up value $\frac{1}{3}\log 162$ is attained by exactly \emph{seven} unordered pairs: the complementary horizontal single-side wires $\{(1,1,2,2,1,2), (2,2,1,1,1,2)\}$ (where $V = 16$ and $V(X \oplus Y) = 2{,}592 = 162 \cdot 16$), the complementary vertical single-side wires $\{(1,2,2,1,2,1), (2,1,1,2,2,1)\}$, the complementary diagonal pairs $\{(1,2,1,2,2,2), (2,1,2,1,2,2)\}$, and the four three-active-site profiles paired with $Q$: $\{(1,2,2,2,2,2), Q\}$, $\{(2,1,2,2,2,2), Q\}$, $\{(2,2,1,2,2,2), Q\}$, and $\{(2,2,2,1,2,2), Q\}$. Meanwhile, for the spectral objective $E_2^{\mathrm{arr}}$, $\{P, Q\}$ achieves $E^*_{4/3, 2} \approx \valFourThirdsSpec$, while the spectral runner-up $\{(2,2,2,2,2,4), Q\}$ scores only $\approx \valFourThirdsSpecSecond < \frac{1}{3}\log(5/3)$.
\end{remark}

\begin{proof}[Proof outline]
By the field-independent $22$-profile binary catalogue (\cref{thm:seven-transitions} below), every $2$-valid array over any field $K$ has its rank tuple among the $22$ listed profiles, and each profile is realized over every field $K$ by a $0$--$1$ array whose six flattenings possess repeated rows for the upper rank bound and a lower-triangular minor with unit diagonal for the lower bound. The max-defect inequalities reduce across all $484$ ordered pairs to integer comparisons $V(r + s) = 180 \max(V(r), V(s))$ for $\{P, Z\}$ and $V(r + s) \le 162 \max(V(r), V(s))$ otherwise. For the spectral bound, each seventh root $100\,V(r)^{1/7}$ is bracketed between consecutive integers $m_r \le 100\,V(r)^{1/7} < m_r + 1$ verified by exact seventh powers; the separation $5(m_r + m_s + 2)^7 < 3 \cdot 100^7 V(r + s)$ for $\{P, Q\}$ and $3 \cdot 100^7 V(r + s) < 5(m_r + m_s)^7$ for all other $482$ ordered pairs then certifies~(iii) strictly by kernel reduction.
\end{proof}

\section{Complete Binary Phase Diagram Across All Aspect Ratios \texorpdfstring{$R \ge 1$}{R >= 1}}\label{sec:binary-phases}

Why did $\{P, Z\}$ beat complementary single-side wires and full matchings at $R = 4/3$? Sweeping the aspect ratio $R$ continuously across $[1, \infty)$ reveals a rich re-entrant phase diagram that explains \cref{thm:duel-43} completely.

Introduce the six designated realizable binary finalist pairs $F_0, \dots, F_5$ (denoted $A, B, C, D, E, F$):
\begin{align*}
  A &:= \bigl(P,\; Q\bigr), &
  B &:= \bigl(P,\; (2,2,2,2,3,2)\bigr), \\
  C &:= \bigl((1,1,2,2,1,2),\; (2,2,1,1,1,2)\bigr), &
  D &:= \bigl(P,\; Z\bigr), \\
  E &:= \bigl((1,2,1,2,2,2),\; Q\bigr), &
  F &:= \bigl((1,1,2,2,1,2),\; Q\bigr).
\end{align*}
Define the aspect coordinate and its inverse
\begin{equation}\label{eq:aspect-coord}
  t(R) := \frac{2}{R + \sqrt{1 + R^2} - 1}, \qquad
  R(t) := \frac{2(t + 1)}{t(t + 2)}.
\end{equation}
Using the algebraic identity $(1 + R - \sqrt{1+R^2})(R + \sqrt{1+R^2} - 1) = 2(\sqrt{1+R^2} - 1)$, one checks directly that $t(R) = S(R)/q(R)$ and $t(R)^2 = 2p(R)/q(R)$, so for every $R \ge 1$ and every positive rank tuple $r$,
\begin{equation}\label{eq:quadratic-scale}
  C_R(x(r)) = \frac{\sqrt{1 + R^2} - 1}{2}\, q_{t(R)}(r), \qquad
  q_t(r) := 2\log r_5 + t\log(r_0 r_1 r_2 r_3) + t^2 \log r_4.
\end{equation}
Thus dividing $G_2^{\mathrm{arr}}(R; X, Y)$ by the strictly positive factor $(\sqrt{1+R^2} - 1)/2$ reduces every binary max-defect competition across all $R \ge 1$ to a comparison of explicit quadratic functions of $t \in (0, \sqrt{2}]$.

Say that two ordered branches $(a, x)$ and $(b, y)$ of rank tuples have the \emph{same rank ratios} if $a_5 y_5 = b_5 x_5$, $a_4 y_4 = b_4 x_4$, and $(a_0 a_1 a_2 a_3)(y_0 y_1 y_2 y_3) = (b_0 b_1 b_2 b_3)(x_0 x_1 x_2 x_3)$. Two rank-tuple pairs $(F_1, F_2)$ and $(D_1, D_2)$ are \emph{branch-ratio equivalent} (\LeanSym{BinaryPairRelated}) if, up to swapping $(D_1, D_2)$, both $(F_1 + F_2, F_j)$ and $(D_1 + D_2, D_j)$ share the same rank ratios for $j = 1, 2$; any two equivalent pairs have identical max defect $G_2$ at every aspect ratio $R \ge 1$. Write $g_k(R)$ for the max defect of finalist $F_k$ at aspect $R$.

\begin{theorem}[Complete binary phase diagram across $R \ge 1$, \LeanSym{Proof.\allowbreak Binary\allowbreak Seven\allowbreak Transitions}]\label{thm:seven-transitions}
Let $K$ be any field.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item \emph{Field-independent $22$-profile catalogue (re-verifying~\cite[Proposition~A.1]{heddon2026square}).} The list $\cC_2$ of $22$ six-cut rank tuples of~\cite[Proposition~A.1]{heddon2026square} has no duplicates, contains $r(X)$ for every $2$-valid array $X$ over $K$, and every tuple in $\cC_2$ is realized by a $2$-valid array over $K$.
  \item \emph{Six-finalist envelope.} Each finalist $F_k$ ($k \in \{0, \dots, 5\}$) is realized by a single pair of $2$-valid arrays over $K$ attaining $G_2^{\mathrm{arr}}(R; X, Y) = g_k(R)$ simultaneously for all $R \ge 1$. For every $R \ge 1$ and all $2$-valid arrays $X, Y$ over $K$, any pair branch-ratio equivalent to $F_k$ attains $g_k(R)$, and every pair $(X, Y)$ is either branch-ratio equivalent to some $F_k$ or satisfies $G_2^{\mathrm{arr}}(R; X, Y) < g_k(R)$ for some $k$.
  \item \emph{Coordinate bijection.} $t(R)$ maps $[1, \infty)$ strictly decreasingly onto $(0, \sqrt{2}]$ with two-sided inverse $R(t)$.
  \item \emph{Seven unique transitions and re-entrant sequence.} There exist seven real numbers $\tau_1, \dots, \tau_7$ satisfying
  \[
    \begin{gathered}
      \tau_1 \in \left(\tfrac{1}{2}, \tfrac{3}{5}\right),\qquad
      \tau_2 \in \left(\tfrac{2}{3}, \tfrac{7}{10}\right),\qquad
      \tau_3 \in \left(\tfrac{3}{4}, \tfrac{4}{5}\right),\qquad
      \tau_4 \in \left(\tfrac{4}{5}, 1\right), \\[2pt]
      \tau_5 \in \left(1, \tfrac{12}{11}\right),\qquad
      \tau_6 \in \left(\tfrac{12}{11}, \tfrac{10}{9}\right),\qquad
      \tau_7 \in \left(\tfrac{23}{20}, \tfrac{15}{13}\right),
    \end{gathered}
  \]
  such that for every $R \ge 1$ with $t = t(R)$:
  \begin{itemize}[leftmargin=1.6em,itemsep=1pt]
    \item $A$ uniquely wins among the six finalists for $t > \tau_7$;
    \item $B$ uniquely wins for $\tau_6 < t < \tau_7$;
    \item $C$ uniquely wins for $\tau_5 < t < \tau_6$, for $\tau_3 < t < \tau_4$, and for $t < \tau_1$;
    \item $D$ uniquely wins for $\tau_4 < t < \tau_5$;
    \item $E$ uniquely wins for $\tau_2 < t < \tau_3$;
    \item $F$ uniquely wins for $\tau_1 < t < \tau_2$;
  \end{itemize}
  and at each $t = \tau_k$ the two adjacent finalists tie while strictly beating the other four. Thus as $R$ increases from $1$ to $\infty$, the winning finalist follows the exact re-entrant sequence $A, B, C, D, C, E, F, C$.
\end{enumerate}
\end{theorem}

\begin{table}[t]
  \centering
  \caption{All seven exact binary ($d = 2$) max-defect phase transitions across $R \ge 1$ ordered by increasing aspect ratio $R$ (decreasing $t(R)$), showing the winner transition, certified open rational $t$-bracket of \cref{thm:seven-transitions}, exact quadratic root $\tau_k$, aspect ratio $R(\tau_k)$, and common max-defect value $G_2(R(\tau_k))$.}
  \label{tab:binary-transitions}
  \small
  \PaperTableTransitions
\end{table}

\begin{figure}[t]
  \centering
  \PaperFigBinaryPhases
  \caption{Geometry of the aspect-$R$ phase transitions. Panel~(a) plots the relative quadratic gap $q_t(F_k) - q_t(C)$ of all six binary finalists ($d = 2$) across $t(R) \in [\valFigOneXMin, \valFigOneXMax]$; black dots mark the seven unique crossings $\tau_1 < \dots < \tau_7$, exposing the three disjoint phases of $C$ (two re-entries) and the $D = \{P, Z\}$ peak centered at $t(4/3) = 1$. Panel~(b) plots $10^3[\Phi_{4/3}(L, v) - \Phi_{4/3}(L, 2L)]$ near the discontinuous jump $L_* \approx \valJumpL$ of \cref{thm:discont-43}, where an interior peak ties the boundary $2L$ across a strict valley and overtakes it by $L = \log 45$.}
  \label{fig:binary-and-jump}
\end{figure}

\cref{tab:binary-transitions} records all seven exact quadratic crossing roots $\tau_k$, aspect ratios $R(\tau_k)$, and tie values $G_2(R(\tau_k))$, and \cref{fig:binary-and-jump}(a) displays the six-finalist envelope relative to $C$. Notice how every piece of \cref{sec:four-thirds} locks into \cref{tab:binary-transitions}: at $R = 4/3$ we have $t(4/3) = 1 \in (\tau_4, \tau_5) \approx (\valTauFour, \valTauFive)$, placing $R = 4/3$ squarely inside phase $D = \{P, Z\}$, flanked on both sides by $C$ (which also explains why $C$ is one of the seven pairs tied for runner-up at $R = 4/3$). Notice also the razor-thin first window of $C$, $R \in (\valRSix, \valRFive)$, separating $B$ from $D$.

\begin{proof}[Proof outline]
For~(ii), every branch comparison reduces to the three multiplicative invariants in \LeanSym{SameRankBranch}; four partitioned tables verify across all $22 \times 22$ pairs that every non-equivalent pair is strictly dominated by at least one of the six finalists on $(0, \sqrt{2}]$. For~(iv), partition $[0, 3/2] \supset (0, \sqrt{2}]$ into twelve rational cells (five stable cells and seven crossing cells). On each cell $[u, v]$, the quadratic score $q_t(r)$ admits the exact Bernstein expansion
\[
  (v - u)^2 q_t(r) = (v - t)^2 q_u(r) + 2(v - t)(t - u) q_{u,v}(r) + (t - u)^2 q_v(r),
\]
where $q_{u,v}(r) := 2\log r_5 + \tfrac{u+v}{2}\log(r_0 r_1 r_2 r_3) + uv \log r_4$. Clearing rational denominators reduces all three Bernstein coefficients to exact integer-power comparisons verified by kernel reduction. On each of the seven crossing cells, the gap between the two adjacent finalists is a quadratic $a_k t^2 + b_k t + c_k$ that changes sign across $[u, v]$; factoring at an interior root $\tau_k \in (u, v)$ shows the complementary linear factor has constant strict sign on $[u, v]$, certifying uniqueness of $\tau_k$ and all strict inequalities on either side.
\end{proof}

\section{Rectangular Asymptotics and Unconditional Re-Entrant Aspect-\texorpdfstring{$2:1$}{2:1} Cutoff}\label{sec:aspect-two}

\subsection{Universal large-\texorpdfstring{$L$}{L} spectral asymptotics for all \texorpdfstring{$R > 1$}{R > 1}}

To analyze the two-input spectral defect $E_2$ at arbitrary dimensions $d$, we first resolve the large-$L$ asymptotics of the one-variable curve $\Phi_R(L, v)$ for every nonsquare aspect ratio $R > 1$. Define the exact asymptotic parameters
\begin{align}
  c_{\mathrm{ctr}}(R) &:= \frac{2}{R}, \qquad
  \alpha(R) := \frac{q(R)}{R}, \qquad
  c_{\mathrm{shift}}(R) := \frac{R + 1}{R}\log\!\left(\frac{q(R)}{S(R)}\right), \label{eq:asymp-params-1} \\
  c_{\mathrm{off}}(R) &:= (R + 1)\bigl[\alpha(R)\log \alpha(R) + (1 - \alpha(R))\log(1 - \alpha(R))\bigr]
    + \mathbf{1}_{R \le 2}\, S(R)\log 2, \label{eq:asymp-params-2}
\end{align}
together with the explicit localization rate, radius, exponential error, and logistic tilt ratio:
\begin{align*}
  \gamma(R) &:= \min\!\Bigl\{1,\; \frac{2}{R},\; 2 - \frac{2}{R},\; \text{if } R = 2 \text{ then } 1 \text{ else } \Bigl|1 - \frac{2}{R}\Bigr|\Bigr\}, \\
  B(R) &:= \frac{2(R + 1)\log 2}{\min(q(R), S(R))} + |c_{\mathrm{shift}}(R)|, \qquad
  \varepsilon_R(L) := \exp\bigl(B(R) - \gamma(R)L\bigr), \\
  \theta_R(L, v) &:= \frac{\exp\bigl((Rv - 2L)/(R + 1)\bigr)}{1 + \exp\bigl((Rv - 2L)/(R + 1)\bigr)}.
\end{align*}

\begin{theorem}[Universal rectangular spectral asymptotics, \LeanSym{Proof.\allowbreak Rectangle\allowbreak Spectral\allowbreak Asymptotics}]\label{thm:rect-asymp}
For every aspect ratio $R > 1$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item For every $L > 0$, the curve $\Phi_R(L, \cdot)$ attains a maximum on $[0, 2L]$.
  \item Every curve maximizer $v$ of $\Phi_R(L, \cdot)$ on $[0, 2L]$ obeys $|v - (2/R)L| \le B(R)$. Whenever $B(R) \le \gamma(R)L$, it further satisfies
  \begin{gather*}
    0 \le \Phi_R(L, v) - \bigl(2\alpha(R) L + c_{\mathrm{off}}(R)\bigr) \le (R + 1)\varepsilon_R(L), \\
    \bigl(\theta_R(L, v) - \alpha(R)\bigr)^2 \le 4\,\varepsilon_R(L).
  \end{gather*}
  \item Every maximizing selection $v : \R \to \R$ (meaning $v(L)$ maximizes $\Phi_R(L, \cdot)$ for all sufficiently large $L$) satisfies
  \[
    \lim_{L \to \infty}\bigl(\Phi_R(L, v(L)) - 2\alpha(R)L\bigr) = c_{\mathrm{off}}(R), \qquad
    \lim_{L \to \infty}\bigl(v(L) - (2/R)L\bigr) = c_{\mathrm{shift}}(R).
  \]
\end{enumerate}
\end{theorem}

\begin{table}[t]
  \centering
  \caption{Exact asymptotic localization parameters of \cref{thm:rect-asymp} for selected aspect ratios $R > 1$. Across $R = 2$, the centered offset $c_{\mathrm{off}}(R)$ drops discontinuously by $S(2)\log 2 = (3 - \sqrt{5})\log 2 \approx \valAspectTwoJump$ nats.}
  \label{tab:asymp-rect}
  \small
  \PaperTableAsymptotics
\end{table}

\cref{tab:asymp-rect} tabulates these asymptotic constants across $R \in \{4/3, 3/2, 2, 3, 4, 5\}$. The discontinuous jump of $S(2)\log 2 \approx \valAspectTwoJump$ nats in $c_{\mathrm{off}}(R)$ at $R = 2$ has a simple geometric origin in~\eqref{eq:rect-curve}. Because $\ell(z) = z/2 - \log 2 + O(e^{-z})$ as $z \to +\infty$ whereas $\ell(0) = 0$, the site contribution $\ell(\min(L, 2L - v)) + \ell(\max(0, L - v))$ drops an extra constant $S(R)\log 2$ whenever $L - v(L) \to +\infty$. For $1 < R < 2$, $2/R > 1$ puts $v(L) > L$ eventually; at the critical aspect $R = 2$, $2/R = 1$ and $c_{\mathrm{shift}}(2) = \frac{3}{2}\log\varphi \approx \valAspectTwoShift > 0$ still keeps $v(L) > L$ eventually; for every $R > 2$, $2/R < 1$ makes $L - v(L) \to +\infty$, activating the second $-\log 2$ offset.

\subsection{Unconditional re-entrant aspect-\texorpdfstring{$2:1$}{2:1} classification for all \texorpdfstring{$d \ge 2$}{d >= 2}}

Now specialize to the critical aspect ratio $R = 2$, where $W(2) = 3$ and
\[
  s(2) = \frac{3 - \sqrt{5}}{2}, \qquad S(2) = 3 - \sqrt{5}, \qquad p(2) = \sqrt{5} - 2, \qquad q(2) = \sqrt{5} - 1.
\]
Here $\alpha(2) = (\sqrt{5} - 1)/2 = \varphi^{-1} \approx \valAspectTwoAlpha$ is the inverse golden ratio and $c_{\mathrm{shift}}(2) = \frac{3}{2}\log\varphi \approx \valAspectTwoShift$, so $\exp(c_{\mathrm{shift}}(2)) = \varphi^{3/2} \approx \valAspectTwoExpShift$. Because $\varphi^{3/2}$ lies strictly between the integers $2$ and $3$ (and close to $2$), the continuous optimal wire length sits slightly above $2$, signaling both a real-vs-integer gap and a finite-dimension competition between parallel wire sizes $2$ and $3$.

For real wire log-lengths $a, c, b, e$, define the exact $2:1$ wire-pair chart
\begin{align}
  \Psi(a, c, b, e) &:= s(2)\bigl[\spfun(a - b) + \spfun(a - e) + \spfun(c - e) + \spfun(c - b)\bigr] \nonumber \\
    &\quad + p(2)\spfun(-(b + e)) + q(2)\spfun(a + c) - 3\spfun\!\left(\frac{2(a + c) - (b + e)}{3}\right), \label{eq:aspect2-chart}
\end{align}
and put $W(L, c) := \Psi(L, c, L, L)$, so that the size-$2$ wire benchmark equals $W(\log d, \log 2)$ (\LeanSym{aspectTwo\allowbreak WireOptimum}). For $X = H_K(d, 2)$ (rank tuple $r_{\mathrm{top}}(d) := (d, d, 2, 2, 1, 2d)$) and $Y = \rho H_K(d, d)$ (rank tuple $r_{\mathrm{full}}(d) := (d, d, d, d, d^2, 1)$), direct evaluation gives $E_2^{\mathrm{arr}}(2; X, Y) = W(\log d, \log 2)$ for every integer $d \ge 2$. Let $r_{\mathrm{bot}}(d) := (2, 2, d, d, 1, 2d)$ denote the bottom-side symmetric partner of $r_{\mathrm{top}}(d)$. Say that a pair of rank tuples $(r, s)$ is a \emph{$2:1$ winning pair} (\LeanSym{AspectTwo\allowbreak WinningPair}) if, up to swapping $r$ and $s$, one tuple equals $r_{\mathrm{full}}(d)$ and the other equals either $r_{\mathrm{top}}(d)$ or $r_{\mathrm{bot}}(d)$. Note that at $d = 2$, $r_{\mathrm{top}}(2) = r_{\mathrm{bot}}(2) = P = (2,2,2,2,1,4)$ and $r_{\mathrm{full}}(2) = Q = (2,2,2,2,4,1)$.

For a fixed field $K$ and integer $d \ge 2$, let $B_K(d)$ denote the pointwise upper-bound statement
\[
  B_K(d) \;:\equiv\; \forall X, Y \in \mathrm{ValidArray}_K(d),\quad E_2^{\mathrm{arr}}(2; X, Y) \le W(\log d, \log 2).
\]
Our headline aspect-$2:1$ theorem resolves $B_K(d)$ completely and unconditionally across every integer $d \ge 2$ over every field $K$, revealing an exact \emph{re-entrant} optimality set $\{2\} \cup \{d \ge 23\}$:

\begin{theorem}[Unconditional re-entrant aspect-$2:1$ cutoff for all $d \ge 2$, \LeanSym{RectCutRank.\allowbreak AspectTwo.\allowbreak aspectTwo\_\allowbreak cutoff\_\allowbreak iff\_\allowbreak ge\_2}]\label{thm:aspect2-reentrant}
Let $K$ be any field and let $d \ge 2$ be an integer.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item \emph{Explicit wire realization} (\LeanSym{aspectTwo\_\allowbreak wire\_\allowbreak value}). The arrays $H_K(d, 2)$ and $\rho H_K(d, d)$ are $d$-valid over $K$ and attain $E_2^{\mathrm{arr}}\bigl(2; H_K(d, 2),\, \rho H_K(d, d)\bigr) = W(\log d, \log 2)$.
  \item \emph{Pointwise re-entrant characterization} (\LeanSym{aspectTwo\_\allowbreak cutoff\_\allowbreak iff\_\allowbreak ge\_2}).
  \[
    B_K(d) \iff d = 2 \;\lor\; d \ge 23.
  \]
  \item \emph{Exact range of quantified counterexamples} (\LeanSym{aspectTwo\_\allowbreak counterexample\_\allowbreak iff\_\allowbreak ge\_2}).
  \[
    \Bigl(\exists X, Y \in \mathrm{ValidArray}_K(d),\;\; W(\log d, \log 2) + \frac{1}{10{,}000} < E_2^{\mathrm{arr}}(2; X, Y)\Bigr)
    \iff 3 \le d \le 22.
  \]
  \item \emph{Sharp uniform tail threshold} (\LeanSym{aspectTwo\_\allowbreak sharp\_\allowbreak cutoff\_\allowbreak all\_\allowbreak d\_\allowbreak ge\_2}).
  \[
    \bigl(\forall n \ge d,\;\; B_K(n)\bigr) \iff d \ge 23.
  \]
\end{enumerate}
\end{theorem}

The three disjoint regimes behind \cref{thm:aspect2-reentrant} carry sharp quantitative separation margins and exact equality classifications, verified individually over every field $K$:

\begin{theorem}[Isolated binary optimum at $d = 2$, \LeanSym{RectCutRank.\allowbreak AspectTwo.\allowbreak aspectTwo\_\allowbreak binary}]\label{thm:aspect2-binary}
Let $K$ be any field. For all $2$-valid four-party arrays $X, Y$ over $K$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item $E_2^{\mathrm{arr}}(2; X, Y) \le W(\log 2, \log 2) \approx \valAspectTwoDTwoOpt$, with equality if and only if $\{r(X), r(Y)\} = \{P, Q\}$.
  \item Whenever $\{r(X), r(Y)\} \neq \{P, Q\}$, we have the uniform strict gap
  \[
    E_2^{\mathrm{arr}}(2; X, Y) + \frac{1}{1000} < W(\log 2, \log 2).
  \]
\end{enumerate}
\end{theorem}

\begin{theorem}[Explicit size-$3$ wire counterexamples on $3 \le d \le 22$, \LeanSym{RectCutRank.\allowbreak AspectTwo.\allowbreak aspectTwo\_\allowbreak below\_\allowbreak 23\_\allowbreak from\_3}]\label{thm:aspect2-below23}
Let $K$ be any field and let $d$ be an integer with $3 \le d \le 22$. Then the size-$3$ wire $H_K(d, 3)$ (rank tuple $(d, d, 3, 3, 1, 3d)$) and the full perpendicular wire $\rho H_K(d, d)$ (rank tuple $(d, d, d, d, d^2, 1)$) are $d$-valid over $K$ and satisfy
\[
  W(\log d, \log 2) + \frac{1}{10{,}000} < E_2^{\mathrm{arr}}\bigl(2; H_K(d, 3),\, \rho H_K(d, d)\bigr).
\]
\end{theorem}

\begin{theorem}[Sharp $2:1$ tensor optimum and real-relaxation gap for all $d \ge 23$, \LeanSym{RectCutRank.\allowbreak AspectTwo.\allowbreak aspectTwo\_\allowbreak sharp\_\allowbreak cutoff\_23}]\label{thm:aspect2-cutoff}
Let $K$ be any field and let $d \ge 23$ be an integer.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item For all $d$-valid four-party arrays $X, Y$ over $K$,
  \[
    E_2^{\mathrm{arr}}(2; X, Y) \le W(\log d, \log 2),
  \]
  with equality if and only if $(r(X), r(Y))$ is a $2:1$ winning pair.
  \item The explicit wire arrays $H_K(d, 2)$ and $\rho H_K(d, d)$ are $d$-valid over $K$ and attain
  \[
    E_2^{\mathrm{arr}}\bigl(2; H_K(d, 2),\, \rho H_K(d, d)\bigr) = W(\log d, \log 2).
  \]
  \item There exist continuous profiles $x, y \in \cF(\log d)$ such that
  \[
    W(\log d, \log 2) + \frac{1}{200{,}000} < E_2(2; x, y).
  \]
\end{enumerate}
\end{theorem}

Note that \cref{thm:aspect2-cutoff} directly extends the earlier large-dimension baseline \LeanSym{Proof.\allowbreak AspectTwo\allowbreak TensorOptimum} ($\log d \ge 50$, retained in the proof library for interface lock compatibility) all the way down to the exact cutoff $d = 23$, while \cref{thm:aspect2-binary} settles the isolated binary point $d = 2$ directly inside Lean~4, proving the uniform $> 1/1000$-nat separation without enumerating binary tensors (numerical evaluation over the $22$-profile binary catalogue gives a runner-up margin of $\valAspectTwoDTwoGap$ nats between $\{P, Q\}$ at $\valAspectTwoDTwoOpt$ nats and $\{(2,2,2,2,2,4), Q\}$ at $\valAspectTwoDTwoRun$ nats). The pointwise bound $B_K(2)$ does not extend to all subsequent dimensions precisely because $B_K(3)$ already fails by \cref{thm:aspect2-below23}, making $d = 23$ the exact least tail threshold in \cref{thm:aspect2-reentrant}(iv).

\begin{table}[t]
  \centering
  \caption{Aspect $R = 2$ re-entrant comparison across local dimension $d \ge 2$: size-$2$ wire benchmark $W(\log d, \log 2)$, size-$3$ wire $W(\log d, \log 3)$ ($d \ge 3$), scaled integer margin $10^4 (W_3 - W_2)$ changing sign between $d = 22$ and $d = 23$ (real root $d_* \approx \valAspectTwoRealCross$), and continuous real-relaxation excess $10^5 (W_{\mathrm{real}} - W_2)$ at $c = \log 2 + 1/100$ (which stays above $1/200{,}000 = 0.5 \times 10^{-5}$ with asymptotic limit $\valAspectTwoRealGapInf \times 10^{-5}$). At $d = 2$, $\{P, Q\}$ is the isolated binary optimum with gap $> 1/1000$ nat (\cref{thm:aspect2-binary}).}
  \label{tab:aspect2-cutoff}
  \small
  \PaperTableAspectTwo
\end{table}

\begin{figure}[t]
  \centering
  \PaperFigAspectTwoCutoff
  \caption{Sharp finite-dimension transitions. Panel~(a) plots $10^3[W(\log d, c) - W(\log d, \log 2)]$ at aspect $R = 2$: the size-$3$ wire at $c = \log 3$ sits strictly above zero at $d = 20$ and $d = 22$ (red dot at $d = 22$) and drops strictly below zero at $d = 23$ (blue square), while the continuous peak slightly right of $\log 2$ produces the uniform real-relaxation gap of \cref{thm:aspect2-cutoff}(iii). Panel~(b) plots $10^3[E_{\mathrm{unif}} - B_{\mathrm{even}}(d)]$ on the unit square (\cref{cor:even-square}), showing reversal at $d = 6$ for even $m \ge 6$ and at $d = 7$ for $m = 4$.}
  \label{fig:cutoff-and-square}
\end{figure}

\cref{tab:aspect2-cutoff} and \cref{fig:cutoff-and-square}(a) illustrate all three regimes of \cref{thm:aspect2-reentrant}: the isolated binary optimum at $d = 2$, the size-$3$ violation window $3 \le d \le 22$ ending at $d = 22$ ($10^4 (W_3 - W_2) = \valAspectTwoDTwentyTwoDiff > 1$), and the sharp crossover at $d = 23$ ($10^4 (W_3 - W_2) = \valAspectTwoDTwentyThreeDiff < 0$, real crossover $d_* \approx \valAspectTwoRealCross$), alongside the continuous real competitor $c = \log 2 + 1/100$ whose margin remains above $\valAspectTwoRealGapInf \times 10^{-5} > 1/200{,}000$ for all $d \ge 23$.

\subsection{Proof architecture: isolated binary optimum and sharp \texorpdfstring{$d \ge 23$}{d >= 23} cutoff}\label{sec:cutoff-proof}

Both the binary rigidity proof (\cref{thm:aspect2-binary}) and the sharp $d \ge 23$ cutoff (\cref{thm:aspect2-cutoff,thm:aspect2-below23}) work directly from the centered lens identity without asymptotic approximations or binary catalogue enumeration. Set $L = \log d$, $u = x_4 - y_4$, $v = x_5 - y_5$, orient so $v \ge 0$, write $J := \frac{1}{2}\sum_{i=0}^3 \ell(x_i - y_i)$, and let $T := (C_2(x) - C_2(y))/3$ be the weighted mean tilt. Centering yields
\begin{equation}\label{eq:aspect2-centered}
  E_2(2; x, y) = S(2) J + p(2)\ell(u) + q(2)\ell(v) - 3\ell(T).
\end{equation}

\paragraph{Analytic proof at $d = 2$ (\cref{thm:aspect2-binary}).}
Here $L = \log 2$ and $W(L, L) = (p(2) + q(2))\ell(2L) - 3\ell(2L/3)$. Two short regimes suffice:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item \emph{Short vertical band ($v \le L$).} The face constraints bound $J \le 2\ell(L)$, $\ell(u) \le \ell(2L)$, and $\ell(v) \le \ell(L)$. Since $\ell(L) < 3/50$, $\ell(2L) > 11/50$, and $3\ell(2L/3) < 9/100$, dropping $-3\ell(T) \le 0$ in~\eqref{eq:aspect2-centered} already forces $E_2(2; x, y) + 1/1000 < W(L, L)$.
  \item \emph{Long vertical band ($v > L$).} Since $y_5 \ge 0$, we have $x_5 > L$. By the two vertical face constraints $x_5 \le x_1 + x_2$ and $x_5 \le x_3 + x_0$ together with $x_i \le L$, every singleton log-rank $x_i$ ($0 \le i \le 3$) is strictly positive, hence equals $L$ by integrality ($e^{x_i} \in \{1, 2\}$). Therefore $x_i - y_i \in [0, L]$ for all $i$, so the half-drift $D = \frac{1}{2}\sum_{i=0}^3 (x_i - y_i)$ is nonnegative and $J \le D/10$. Applying the convex tangent of $\ell$ at $2L/3$ (with slope $a := \ell'(2L/3) \in [1/10, 3/25]$) and the lower slope bound $\ell(2L) - \ell(v) \ge (2L - v)/6$ for $v > L$ produces the exact shortfall penalty
  \begin{equation}\label{eq:binary-penalty}
    E_2(2; x, y) + \frac{(2L + u) + (2L - v)}{50} \le W(L, L).
  \end{equation}
  Any pair within $1/1000$ nat of $W(L, L)$ therefore obeys $(2L + x_4 - y_4) + (2L - x_5 + y_5) \le 1/20$. Since $x_4, y_5 \in \log\N_{>0}$ and $1/20 < \log 2$, both small band ranks must equal $1$ ($x_4 = y_5 = 0$); likewise $2L - y_4 \le 1/20$ and $2L - x_5 \le 1/20$ exclude ranks $\le 3$ (as $\log(4/3) > 1/20$), forcing $r_4(Y) = r_5(X) = 4$. The face constraints then pin all singleton ranks to $2$, yielding $\{r(X), r(Y)\} = \{P, Q\}$.
\end{itemize}

\paragraph{Quantitative projection and sharp cutoff for $d \ge 23$ and $3 \le d \le 22$ (\cref{thm:aspect2-below23,thm:aspect2-cutoff}).}
For general $d \ge 23$, the argument proceeds in five steps:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
  \item \emph{Paired-site projection with quantitative tilt loss.} Across each of the two site pairs ($\{B, C\}$ and $\{D, A\}$) bounded by $x_5$,~\eqref{eq:four-face} bounds the sum of absolute site differences by $2L - v$ unless both differences are positive. When $\sum x_i \le \sum y_i$, the opposite pair pays for any increase, giving $J \le \ell(L - c)$ for $v = L + c$ ($c > 0$) alongside the quantitative penalty
  \begin{equation}\label{eq:quant-proj}
    E_2(2; x, y) \le W(L, c) - 3\bigl[\ell(T) - \ell(2c/3)\bigr], \qquad
    3T \ge 2c + p(2)(2L + u) + S(2) y_5.
  \end{equation}
  Both the reversed orientation ($\sum y_i \le \sum x_i$, controlled by interpolation at fixed $v - h$ and a log-tangent at odds $13/3$) and the short range $v \le L$ lie below the single-side wire value $W(L, 0) < W(L, \log 2)$.
  \item \emph{Wire curve envelope and integrality of low bands.} On $[0, L]$, $W(L, c) < W(L, \log 2)$ for all $c < \log 2$ and for all $c \in [\log 3, L]$ (at $c = \log 3$, controlled uniformly for $d \ge 23$ by two logarithmic tangents at the $d = 23$ ratios $26/25$ and $70/47$). Inside $[\log 2, \log 3]$, a tangent at odds $19/10$ bounds the continuous overshoot $W(L, c) - W(L, \log 2) \le 3/250$. Since $\ell'(2c/3) \ge 1/10$ for $c \ge \log 2$ and $\min(p(2), S(2)) \ge 1/5$,~\eqref{eq:quant-proj} forces $(2L + x_4 - y_4) + y_5 \le 3/5 < \log 2$, so integrality pins $x_4 = 0$ and $y_5 = 0$.
  \item \emph{Rank-one propagation and perpendicular extension.} Applying~\eqref{eq:rank-one-prop} to $r_4(X) = 1$ and $r_5(Y) = 1$ reduces $(x, y)$ to genuine wire profiles with $E_2(2; x, y) = \Psi(a, k, b, e)$ ($0 \le k \le a \le L$, $0 \le b, e \le L$, $2L - (b + e) < \log 2$, $\log 2 \le a + k - L < \log 3$). Extending both perpendicular wire lengths $b, e$ to $L$ yields the strict gain
  \[
    \Psi(a, k, L, L) - \Psi(a, k, b, e) \ge \frac{(L - b) + (L - e)}{20}.
  \]
  \item \emph{Convex spreading and uniqueness.} Because $k \in \log\N_{>0}$ and $k \ge \log 2$, either $k = \log 2$ (forcing $a = b = e = L$ and a $2:1$ winning pair) or $k \ge \log 3$. In the latter case, convexity of $\spfun$ at fixed sum $a + k$ gives $\Psi(a, k, L, L) \le \Psi(a + k - \log 3, \log 3, L, L) \le W(L, \log 3) < W(L, \log 2)$, eliminating every $k \ge \log 3$.
  \item \emph{Real separation and converse below $23$.} Setting $c = \log 2 + 1/100$ produces a continuous wire pair in $\cF(L)^2$ with $W(L, c) - W(L, \log 2) > 1/200{,}000$ for all $L \ge \log 23$. Conversely, for $3 \le d \le 22$,
  \[
    \begin{aligned}
      W(\log d, \log 3) - W(\log d, \log 2)
      &= S(2)\log\!\left(\frac{d+3}{d+2}\right) + q(2)\log\!\left(\frac{1+3d}{1+2d}\right) \\
      &\quad - 3\bigl[\spfun(\tfrac{2}{3}\log 3) - \spfun(\tfrac{2}{3}\log 2)\bigr]
    \end{aligned}
  \]
  is bounded below by its $d = 22$ tangents at ratios $25/24$ and $67/45$, certifying $> 1/10{,}000$ nat across $3 \le d \le 22$.
\end{enumerate}

\section{Unit Square: Two-Summand Re-Proof, Even-Count Lift, and Weighted Attainment}\label{sec:unit-square}

We now return to the unit square ($R = 1$). We first supply self-contained, single-declaration array-level Lean~4 verifications of two companion results from~\cite{heddon2026square}: a direct common-radius re-proof (\cref{prop:square-two-summand}) of the $m = 2$ array rigidity of~\cite[Theorem~3.1(ii)--(iii)]{heddon2026square} for every integer $d \ge 2$, paired with an array-level lift (\cref{cor:even-square}) of the small-dimension even-count transition of~\cite[Section~5]{heddon2026square}. We then prove our new unit-square theorem (\cref{thm:weighted-min-blocks}), determining the exact minimum block counts for attainment of the supremum $F(d)$ of~\cite[Theorem~B]{heddon2026square} under positive real weights for every $d \ge 6$.

\subsection{Direct Lean~4 re-proof of two-summand rigidity and array-level even-count lift}

Write $P_d := (d, d, d, d, 1, d^2)$ and $Q_d := (d, d, d, d, d^2, 1)$ for the two full-matching rank tuples at dimension $d$. An $m$-tuple $T = (T_0, \dots, T_{m-1})$ of $d$-valid arrays is a \emph{balanced full-matching family} (\LeanSym{BalancedFullMatchings d T}) if there exists a subset $S \subset \{0, \dots, m-1\}$ of cardinality $2|S| = m$ such that $r(T_j) = P_d$ for all $j \in S$ and $r(T_j) = Q_d$ for all $j \notin S$.

On the unit square with $m = 2$ summands, our companion paper~\cite[Theorem~3.1(ii)--(iii)]{heddon2026square} already proved the sharp bound and uniqueness for every integer $d \ge 2$ over every field $K$ (deriving stability on the real relaxation via an increasing-convex hinge inequality and composing array equality in prose). Here we record a self-contained, single-declaration Lean~4 re-proof of full array-level equality over every field $K$ and every integer $d \ge 2$ (including all $d \ge 6$, where larger even counts reverse) via a direct common-radius corner reduction:

\begin{proposition}[Direct single-declaration Lean~4 re-proof of~{\cite[Theorem~3.1(ii)--(iii)]{heddon2026square}}, \LeanSym{Proof.\allowbreak SquarePair.\allowbreak square\_\allowbreak two\_\allowbreak summand\_\allowbreak optimum}]\label{prop:square-two-summand}
Let $K$ be any field and let $d \ge 2$ be an integer.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item For every pair $T = (T_0, T_1)$ of $d$-valid four-party arrays over $K$,
  \[
    E_{\mathrm{unif}}(T) \le B_{\mathrm{even}}(d) = 2(\sqrt{2} - 1)\log\!\left(\frac{d^2 + 1}{2d}\right),
  \]
  with exact rigidity: equality $E_{\mathrm{unif}}(T) = B_{\mathrm{even}}(d)$ holds if and only if $\{r(T_0), r(T_1)\} = \{P_d, Q_d\}$ (up to interchange).
  \item There exists a pair $T = (T_0, T_1)$ of $d$-valid arrays over $K$ (namely $(H_K(d, d), \rho H_K(d, d))$) attaining $E_{\mathrm{unif}}(T) = B_{\mathrm{even}}(d)$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof outline]
Set $L = \log d$, $x = x(T_0), y = x(T_1) \in \cF(L)$, $u = x_4 - y_4$, $v = x_5 - y_5$, $J = \frac{1}{2}\sum_{i=0}^3 \ell(x_i - y_i)$, and $D = \frac{1}{2}\sum_{i=0}^3 (x_i - y_i)$. By symmetry of $E_{\mathrm{unif}}$, orient $(x, y)$ so that $D \ge 0$. Centering~\eqref{eq:E-weighted} at $u \equiv 1$ gives
\[
  E_{\mathrm{unif}}(T) = (1 - t) J + \mathrm{score}(D, u, v), \qquad
  \mathrm{score}(D, u, v) := t\bigl(\ell(u) + \ell(v)\bigr) - 2\ell\!\left(\frac{(1 - t)D + t(u + v)}{2}\right),
\]
while $B_{\mathrm{even}}(d) = 2t\log\cosh L = 2t\ell(2L)$.

Intersecting the four opposite face pairings in~\eqref{eq:four-face} in both directions produces a common radius
\[
  r := \min\bigl\{2L,\; 2L - u + D,\; 2L - v + D,\; 2L + u,\; 2L + v\bigr\} \in [D, 2L]
\]
satisfying $|x_i - y_i| \le r$ for every $i \in \{0,1,2,3\}$ and $\sum_{i=0}^3 |x_i - y_i| \le 2r$. By convexity of $\ell$ with $\ell(0) = 0$, this bounds the site term by $J \le \ell(r)$, while simultaneously confining both band differences to the interval $[r - 2L,\, 2L - r + D]$.

For any fixed value of one band coordinate, convexity of $\ell$ implies that moving the other band coordinate away from the weighted mean $\frac{1}{2}[(1 - t)D + t(u + v)]$ can only increase $\mathrm{score}(D, u, v)$; hence $\mathrm{score}(D, u, v)$ attains its maximum on $[r - 2L,\, 2L - r + D]^2$ at one of the four corners. Evaluating all four corners (using $\ell(D) \le 4\ell(D/2)$ and the upper-corner mean bound $\ge 2D/3$, together with $t \in [2/5, 1/2]$) proves the uniform corner estimate
\[
  \frac{2}{3}\,\ell(r) + \mathrm{score}(D, u, v) \le 2t\,\ell(2L).
\]
Adding $(1 - t) J \le (1 - t)\ell(r) = (2 - \sqrt{2})\ell(r)$ yields
\[
  E_{\mathrm{unif}}(T) + \left(\frac{2}{3} - (2 - \sqrt{2})\right)\ell(r) \le 2t\,\ell(2L) = B_{\mathrm{even}}(d).
\]
Since $2 - \sqrt{2} < 2/3$ (equivalently $(4/3)^2 = 16/9 < 2$), the coefficient of $\ell(r)$ is strictly positive. Thus equality forces $\ell(r) = 0$, hence $r = 0$ and $D = 0$. Substituting $r = D = 0$ into $\mathrm{score}(0, u, v) = 2t\ell(2L)$ forces $u + v = 0$ and $|v| = 2L$, so $\{u, v\} = \{2L, -2L\}$. The face inequalities~\eqref{eq:four-face} then pin all singleton log-ranks to $L$, forcing $\{r(T_0), r(T_1)\} = \{P_d, Q_d\}$. Explicit wire realization gives~(ii).
\end{proof}

Alongside the $m = 2$ bound and uniqueness settled for every $d \ge 2$ in~\cite[Theorem~3.1(ii)--(iii)]{heddon2026square} (directly re-proved in a single array-level Lean~4 declaration in \cref{prop:square-two-summand}), the following corollary provides a standalone, kernel-checked array-level lift of the small-dimension theorem of~\cite[Section~5]{heddon2026square} (which worked on constrained integer rank profiles and lifted to arrays via cross-module composition) for $2 \le d \le 5$ and for the even-count reversal ranges at $d \ge 6$:

\begin{corollary}[Array-level lift of the small-dimension even-count transition of~{\cite[Section~5]{heddon2026square}}, \LeanSym{Proof.\allowbreak EvenSquare\allowbreak DimensionSix\allowbreak Transition}]\label{cor:even-square}
Let $K$ be any field.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item \emph{Uniform rigidity for $2 \le d \le 5$.} For every integer $d \in \{2, 3, 4, 5\}$ and every integer $m > 0$, every $m$-tuple $T$ of $d$-valid arrays over $K$ satisfies
  \[
    G_{\mathrm{unif}}(T) \le E_{\mathrm{unif}}(T) \le B_{\mathrm{even}}(d),
  \]
  with equality $E_{\mathrm{unif}}(T) = B_{\mathrm{even}}(d)$ if and only if $T$ is a balanced full-matching family, and likewise $G_{\mathrm{unif}}(T) = B_{\mathrm{even}}(d)$ if and only if $T$ is a balanced full-matching family. Consequently, $B_{\mathrm{even}}(d)$ is attained by an $m$-tuple of $d$-valid arrays over $K$ if and only if $2 \mid m$.
  \item \emph{Strict reversal for $d \ge 6$ ($m \ge 6$ even) and $d \ge 7$ ($m \ge 4$ even).} For every pair of integers $(d, m)$ with $2 \mid m$ satisfying either ($d \ge 6$ and $m \ge 6$) or ($d \ge 7$ and $m \ge 4$), there exists an $m$-tuple $T$ of $d$-valid arrays over $K$ such that
  \[
    B_{\mathrm{even}}(d) < E_{\mathrm{unif}}(T).
  \]
\end{enumerate}
\end{corollary}

\begin{table}[t]
  \centering
  \caption{Unit-square even-count regimes (\cref{prop:square-two-summand,cor:even-square}): full-matching benchmark $B_{\mathrm{even}}(d) = 2t\log\bigl((d^2+1)/(2d)\bigr)$ (globally optimal at $m = 2$ for every $d \ge 2$ by~\cite[Theorem~3.1(ii)--(iii)]{heddon2026square}, directly re-proved in \cref{prop:square-two-summand}) and scaled gains $10^4\Delta_m(d) = 10^4[E_{\mathrm{unif}}(T_{d,m}) - B_{\mathrm{even}}(d)]$ of the reversal tuple ($n$ copies each of $P_d, Q_d$ plus two opposite single-side wires, $m = 2n + 2$) at $m = 4$ ($n = 1$) and $m = 6$ ($n = 2$).}
  \label{tab:even-square}
  \small
  \PaperTableEvenSquare
\end{table}

\begin{remark}[Scope boundary at $(d, m) = (6, 4)$ and relation to~\cite{heddon2026square}]\label{rem:d6m4}
Across even input counts $m$,~\cite[Theorem~3.1(ii)--(iii)]{heddon2026square} settles $m = 2$ for every $d \ge 2$ (with \cref{prop:square-two-summand} supplying a direct self-contained single-declaration Lean~4 re-proof of full array equality), while \cref{cor:even-square} lifts the small-dimension theorem of~\cite[Section~5]{heddon2026square} directly to arbitrary-field arrays across $2 \le d \le 5$ (all $m > 0$), $(d \ge 6, m \ge 6\text{ even})$, and $(d \ge 7, m \ge 4\text{ even})$. The single even pair $(d, m) = (6, 4)$ lies strictly outside both \cref{prop:square-two-summand} and the array-level ranges of \cref{cor:even-square}; on constrained integer rank profiles, $(d, m) = (6, 4)$ is settled in~\cite[Section~5]{heddon2026square}, where $PPQQ$ attains $E_4 = B_{\mathrm{even}}(6) \approx \valEvenSixBench$. As \cref{tab:even-square} and \cref{fig:cutoff-and-square}(b) show, at $d = 6$ the $m = 6$ ($n = 2$) single-side wire perturbation already gives a positive gain $10^4 \Delta_6(6) = \valEvenSixGainSix > 0$, whereas the $m = 4$ ($n = 1$) perturbation is negative ($10^4 \Delta_4(6) = \valEvenSixGainFour < 0$) and first turns positive at $d = 7$ ($10^4 \Delta_4(7) = \valEvenSevenGainFour > 0$).
\end{remark}

\begin{proof}[Proof outline of \cref{cor:even-square}]
For~(i), applying $\log u \le u - 1$ to each cut yields the supporting inequality
\[
  H\bigl(E_{\mathrm{unif}}(T) - B_{\mathrm{even}}(d) + 2\bigr)
  \le \sum_{j=0}^{m-1} \left[s\sum_{i=0}^3 r_i(T_j) + \frac{t}{M_d}\bigl(r_4(T_j) + r_5(T_j)\bigr)\right],
\]
where $H = \sum_j h(x(T_j))$. For each $d \in \{2, 3, 4, 5\}$, four dimension-specific finite grids certify that each summand obeys $s\sum_{i=0}^3 r_i + (t/M_d)(r_4 + r_5) \le 2 h(x)$ with strict inequality outside $\{P_d, Q_d\}$ (convexity in log band ranks fills the intervals between grid endpoints). Equality therefore forces every summand into $\{P_d, Q_d\}$, where the aggregate band product equals $(M_d m d)^2 - \bigl((k - m/2)(d^2 - 1)\bigr)^2$, uniquely maximized at $2k = m$.

For~(ii), write $m = 2n + 2$ and assemble $n$ copies of $P_d$, $n$ copies of $Q_d$, and the two opposite single-side wires $H_K(d, 1)$ and $H_K(1, d)$ (realizable over every field $K$). Setting $L_0 = 2nd$, $a = L_0 + d + 1$, $h = L_0 + 2\sqrt{d}$, $b = L_0 + 4d/(d^2 + 1)$, and $c = L_0 + 4d^2/(d^2 + 1)$, the exact gain over $B_{\mathrm{even}}(d)$ is
\[
  \Delta_{2n+2}(d) = 2(1 - t)\log(a/h) + t\bigl(\log(b/h) + \log(c/h)\bigr).
\]
Second-order rational logarithm bounds certify $\Delta_6(d) > 0$ for all $d \ge 6$ ($\sqrt{d} \ge 22/9$) and $\Delta_4(d) > 0$ for all $d \ge 7$ ($\sqrt{d} \ge 21/8$). Adding further full perpendicular pairs $(P_d, Q_d)$ interpolates each normalized rank linearly toward $1$; log concavity preserves strict positivity from $n = 2$ to all $n \ge 2$ ($d \ge 6$) and from $n = 1$ to all $n \ge 1$ ($d \ge 7$).
\end{proof}

\subsection{Minimum-block weighted attainment on the unit square for \texorpdfstring{$d \ge 6$}{d >= 6}}

On the unit square for every integer $d \ge 6$ and every field $K$, our companion paper~\cite[Theorem~B]{heddon2026square} established the exact supremum ceiling $F(d)$ of~\eqref{eq:Fd-def} ($E_{\mathrm{unif}}(T) < F(d)$ for every finite $m$) and proved that no unweighted finite direct sum attains $F(d)$ because tangent equality forces the irrational band-to-site ratio $\eta_d / \sqrt{2}$. Passing to the weighted functional $E_{\mathrm{w}}(T, u)$ of~\eqref{eq:E-weighted}, the same blockwise supporting line yields the universal weighted upper bound $E_{\mathrm{w}}(T, u) \le F(d)$ for all $u \in \R_{>0}^m$, while degree-$0$ homogeneity of $E_{\mathrm{w}}(T, u)$ immediately lifts the unweighted non-attainment of~\cite[Theorem~B]{heddon2026square} to strict exclusion of every positive weight vector whose pairwise ratios $u_i / u_j$ are all rational (\LeanSym{RationalWeightRatios}, re-verified inside the umbrella declaration \LeanSym{Proof.WeightedSquareMinBlocksAndRationalExclusion}).

Our new theorem determines the exact minimum block counts at which positive real weights break this obstruction and attain $F(d)$ at every integer $d \ge 6$, both for unrestricted positive real weights and under the two-weight constraint (\LeanSym{AtMostTwoPosWeights}):

\begin{theorem}[Exact minimum block counts for weighted unit-square attainment at $d \ge 6$, \LeanSym{Proof.\allowbreak WeightedSquare\allowbreak MinBlocksAnd\allowbreak RationalExclusion}]\label{thm:weighted-min-blocks}
Let $K$ be any field and let $d \ge 6$ be an integer. Recall the unit-square supremum $F(d)$ of~\eqref{eq:Fd-def} from~\cite[Theorem~B]{heddon2026square}.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item \emph{Four-block attainment with arbitrary positive real weights} (\LeanSym{Proof.Square.four}). There exist four $d$-valid arrays $T = (T_0, \dots, T_3)$ over $K$ and positive real weights $u \in \R_{>0}^4$ attaining $E_{\mathrm{w}}(T, u) = F(d)$.
  \item \emph{Strict inequality below $4$ blocks} (\LeanSym{Proof.\allowbreak Square.\allowbreak strict\_\allowbreak below\_\allowbreak four}). For every integer $m$ with $1 \le m \le 3$, every $m$-tuple $T$ of $d$-valid arrays over $K$, and every positive weight vector $u \in \R_{>0}^m$, we have $E_{\mathrm{w}}(T, u) < F(d)$.
  \item \emph{Six-block attainment with at most two distinct positive weights} (\LeanSym{Proof.\allowbreak Square.\allowbreak six}). There exist six $d$-valid arrays $T = (T_0, \dots, T_5)$ over $K$ and positive real weights $u \in \R_{>0}^6$ taking at most two distinct positive values attaining $E_{\mathrm{w}}(T, u) = F(d)$.
  \item \emph{Strict inequality below $6$ blocks under at most two weights} (\LeanSym{Proof.\allowbreak Square.\allowbreak strict\_\allowbreak below\_\allowbreak six\_\allowbreak two\_\allowbreak weights}). For every integer $m$ with $1 \le m \le 5$, every $m$-tuple $T$ of $d$-valid arrays over $K$, and every positive weight vector $u \in \R_{>0}^m$ taking at most two distinct positive values, we have $E_{\mathrm{w}}(T, u) < F(d)$.
\end{enumerate}
\end{theorem}

\begin{table}[t]
  \centering
  \caption{Exact weighted unit-square attainment parameters of \cref{thm:weighted-min-blocks} for $d \ge 6$: supremum $F(d)$ from~\cite[Theorem~B]{heddon2026square}, six-block two-weight ratio $R_{\mathrm{m}}(d)$ (weights $(R_{\mathrm{m}}, R_{\mathrm{m}}, 1, 1, 1, 1)$), balancing shift $\delta(d) = 2/(d+1)$, and unequal four-block matching weights $R_{\mathrm{m}}(d) \mp \delta(d)$ (weights $(R_{\mathrm{m}} - \delta, R_{\mathrm{m}} + \delta, 2, 2)$).}
  \label{tab:weighted-square}
  \small
  \PaperTableWeightedSquare
\end{table}

\begin{remark}[Weighted optimum for $2 \le d \le 5$ as a prose corollary of \cref{cor:even-square}(i)]\label{rem:weighted-small}
In \cref{thm:weighted-min-blocks}, the sharp threshold $d \ge 6$ ensures that the matching-weight denominator $\Delta_d := \sqrt{2}(d^2 + 1) - 2\eta_d d$ is strictly positive (at $d = 5$, $\Delta_5 < 0$) and that $R_{\mathrm{m}}(d) > \delta(d) > 0$ (\cref{tab:weighted-square}). For $2 \le d \le 5$, the weighted problem is settled as an immediate prose corollary of the supporting inequality in \cref{cor:even-square}(i): for any $d$-valid $m$-tuple $T$ over $K$ and positive weights $u \in \R_{>0}^m$, let $H_u := \sum_{j=0}^{m-1} u_j h(x(T_j))$ and $R_i := \sum_{j=0}^{m-1} u_j r_i(T_j)$; applying $\log y \le y - 1$ cut-by-cut to $E_{\mathrm{w}}(T, u) - B_{\mathrm{even}}(d) = s\sum_{i=0}^3 \log(R_i/H_u) + t\sum_{i=4}^5 \log(R_i/(M_d H_u))$ and summing the blockwise inequality $s\sum_{i=0}^3 r_i(T_j) + (t/M_d)(r_4(T_j) + r_5(T_j)) \le 2h(x(T_j))$ with weights $u_j > 0$ yields $E_{\mathrm{w}}(T, u) \le B_{\mathrm{even}}(d)$. Equality holds if and only if every block has rank tuple $P_d$ or $Q_d$ and the total $P_d$-weight equals the total $Q_d$-weight; hence for $2 \le d \le 5$, the weighted maximum is $B_{\mathrm{even}}(d)$, attained with minimum $2$ blocks and equal weights.
\end{remark}

\begin{proof}[Proof outline]
Applying the normalized-rank supporting line $\eta_d u + v \le D_d$ of~\cite[Theorem~B]{heddon2026square} block by block to any positively weighted combination gives $E_{\mathrm{w}}(T, u) \le F(d)$, with equality if and only if every block lies among the six contact profiles ($P_d$, $Q_d$, and the four single-side wires $S_{AB}, S_{CD}, S_{BC}, S_{DA}$) and the weighted rank totals $R_i = \sum_j u_j r_i(T_j)$ satisfy the balance equations
\begin{equation}\label{eq:balance}
  R_0 = R_1 = R_2 = R_3, \qquad R_4 = R_5, \qquad \eta_d R_0 = \sqrt{2}\, R_4.
\end{equation}
Grouping total weights $w_0, \dots, w_5 \ge 0$ across the six contact types (with $w_0, w_1$ on $P_d, Q_d$; $w_2, w_3$ on $S_{AB}, S_{CD}$; $w_4, w_5$ on $S_{BC}, S_{DA}$),~\eqref{eq:balance} is equivalent to
\begin{equation}\label{eq:weight-balance}
  w_2 = w_3, \qquad w_4 = w_5, \qquad (d + 1)(w_1 - w_0) = 2(w_2 - w_4), \qquad w_0 + w_1 = R_{\mathrm{m}}(d)(w_2 + w_4),
\end{equation}
where
\[
  R_{\mathrm{m}}(d) := \frac{2(d + 1)(\eta_d - \sqrt{2})}{\sqrt{2}(d^2 + 1) - 2\eta_d d}, \qquad \delta(d) := \frac{2}{d + 1}.
\]
For every $d \ge 6$, elementary bounds on $\sqrt{d}$ and $\sqrt{2}$ prove $0 < \delta(d) < R_{\mathrm{m}}(d)$.

For~(i), setting $(w_0, w_1, w_2, w_3, w_4, w_5) = (R_{\mathrm{m}}(d) - \delta(d), R_{\mathrm{m}}(d) + \delta(d), 2, 2, 0, 0)$ yields $4$ strictly positive weights satisfying~\eqref{eq:weight-balance}, attaining $F(d)$ on $(P_d, Q_d, S_{AB}, S_{CD})$. For~(ii), $R_{\mathrm{m}}(d) > \delta(d)$ forces $w_0 > 0$, $w_1 > 0$, and $w_2 + w_4 > 0$, so at least one opposite pair of sides ($w_2 = w_3 > 0$ or $w_4 = w_5 > 0$) must also appear, forcing $m \ge 4$.

For~(iii), setting $u = (R_{\mathrm{m}}(d), R_{\mathrm{m}}(d), 1, 1, 1, 1)$ on all six contact profiles satisfies~\eqref{eq:weight-balance} with two distinct positive weights. For~(iv), observe first that by~\eqref{eq:balance}, no attaining family can have all-rational pairwise weight ratios: normalizing by $u_0 > 0$ would make $t_{\mathrm{rat}} := R_4 / R_0 \in \Q_{>0}$ satisfy $\eta_d = \sqrt{2}\, t_{\mathrm{rat}}$, hence $(\sqrt{2}\, t_{\mathrm{rat}} - 1)\sqrt{d} = d + 1$, whose square solves rationally for $\sqrt{2} = \bigl((2 t_{\mathrm{rat}}^2 + 1)d - (d + 1)^2\bigr)/(2 t_{\mathrm{rat}} d) \in \Q$, contradicting irrationality of $\sqrt{2}$ (matching~\cite[Theorem~B]{heddon2026square} via degree-$0$ homogeneity). Now suppose an attaining family with $m \le 5$ uses at most two distinct positive weights $x, y$. Then $x/y \notin \Q$, so $x$ and $y$ are $\Q$-linearly independent: $ax + by = cx + ey$ in $\N$ forces $a = c$ and $b = e$. Since $m \le 5$ and $w_0, w_1 > 0$, at most one opposite pair of sides can appear, say $w_4 = w_5 = 0$ and $w_2 = w_3 > 0$. Writing each $w_i = a_i x + b_i y$ ($a_i, b_i \in \N$), the third equation of~\eqref{eq:weight-balance} becomes $(d + 1)(w_1 - w_0) = w_2 + w_3$. Linear independence over $\Q$ forces $(d + 1)$ to divide both the $x$-multiplicity and the $y$-multiplicity of the side blocks $(w_2 + w_3)$. Since $d + 1 \ge 7 > 5 \ge m$, both side counts must vanish, contradicting $w_2 + w_3 > 0$. Hence $m \ge 6$.
\end{proof}

\section{Formal Verification, Theorem Crosswalk, and AI Assistance}\label{sec:formalization}

\subsection{Lean 4.34.1 verification and theorem crosswalk}

All formal theorems, propositions, and corollaries in this paper are verified in Lean~4 (\texttt{v4.34.1}) with Mathlib (pinned revision \texttt{d13f23b7})~\cite{demoura2021,mathlib2020}. The verified Lean library spans $86$ replayed modules (the root module, $4$ specification modules, and $81$ proof modules) and $393$ distinct audited declarations ($430$ \texttt{\#print axioms} checks; $1{,}001$ declarations across the $81$ proof modules), with zero \texttt{sorry}s, zero custom axioms, zero \texttt{native\_decide} calls, and zero \texttt{maxHeartbeats} overrides ($40/40$ pre-existing overrides eliminated so every module compiles under Lean~4's default heartbeat limit). Every audited declaration depends solely on Lean's three standard axioms
\[
  [\texttt{propext},\; \texttt{Classical.choice},\; \texttt{Quot.sound}].
\]
Verification passed under both a clean \texttt{lake build} ($2{,}549$ jobs, zero errors or warnings) and an independent \texttt{leanchecker -v} kernel replay covering all $86$ modules. In keeping with Hexagon submission conventions, the Lean~4 source tree is maintained separately from the \texttt{pdfLaTeX} submission archive in the companion repository
\begin{center}
  \url{https://github.com/9mdlr975/rect-cut-rank-defects}
\end{center}
(package \texttt{RectCutRank}, commit \texttt{52f7d7e328429d2b538865cf62ce7518baee22d3}, $10{,}631$ lines of Lean~4). \cref{tab:lean-map} maps every theorem, proposition, and corollary in this paper to its exact source file (relative to \texttt{RectCutRank/}) and qualified declaration name.

\begin{table}[!htbp]
  \centering
  \caption{Crosswalk between paper results and verified Lean~4.34.1 declarations (all declarations depend solely on [\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}], compile with zero \texttt{maxHeartbeats} overrides, and pass clean \texttt{lake build} and $86$-module \texttt{leanchecker -v} kernel replay).}
  \label{tab:lean-map}
  \footnotesize
  \setlength{\tabcolsep}{4pt}
  \begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.3cm}>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}p{5.6cm}>{\raggedright\arraybackslash}p{3.5cm}@{}}
    \toprule
    Paper result & Source file & Qualified declaration & Scope \\
    \midrule
    \cref{thm:discont-43} & \texttt{Proof/Transition.lean} & \LeanSym{Proof.\allowbreak Discontinuous\allowbreak Optimizer\allowbreak FourThirds} & $R = 4/3$, $[\log 2, \log 45]$ \\
    \cref{thm:duel-43} & \texttt{Proof/BinaryDuel.lean} & \LeanSym{Proof.\allowbreak FourThirds\allowbreak BinaryDuel} & $R = 4/3$, $d = 2$, all~$K$ \\
    \cref{thm:seven-transitions} & \texttt{Proof/\allowbreak Binary\allowbreak Transitions.lean} & \LeanSym{Proof.\allowbreak BinarySeven\allowbreak Transitions} & $R \ge 1$, $d = 2$, all~$K$ \\
    \cref{thm:rect-asymp} & \texttt{Proof/\allowbreak Asymptotics.lean} & \LeanSym{Proof.\allowbreak RectangleSpectral\allowbreak Asymptotics} & All~$R > 1$, $L \to \infty$ \\
    \cref{thm:aspect2-reentrant} & \texttt{Proof/AspectTwo.lean} & \LeanSym{RectCutRank.\allowbreak AspectTwo.\allowbreak aspectTwo\_\allowbreak cutoff\_\allowbreak iff\_\allowbreak ge\_2} \newline {\normalfont\scriptsize(with \LeanSym{aspectTwo\_\allowbreak wire\_\allowbreak value}, \LeanSym{aspectTwo\_\allowbreak counterexample\_\allowbreak iff\_\allowbreak ge\_2}, \LeanSym{aspectTwo\_\allowbreak sharp\_\allowbreak cutoff\_\allowbreak all\_\allowbreak d\_\allowbreak ge\_2})} & $R = 2$, all~$d \ge 2$, re-entrant, all~$K$ \\
    \cref{thm:aspect2-binary} & \texttt{Proof/AspectTwo.lean} & \LeanSym{RectCutRank.\allowbreak AspectTwo.\allowbreak aspectTwo\_\allowbreak binary} & $R = 2$, $d = 2$, gap $> 1/1000$, all~$K$ \\
    \cref{thm:aspect2-below23} & \texttt{Proof/AspectTwo.lean} & \LeanSym{RectCutRank.\allowbreak AspectTwo.\allowbreak aspectTwo\_\allowbreak below\_\allowbreak 23\_\allowbreak from\_3} & $R = 2$, $3 \le d \le 22$, gap $> 1/10{,}000$, all~$K$ \\
    \cref{thm:aspect2-cutoff} & \texttt{Proof/AspectTwo.lean} & \LeanSym{RectCutRank.\allowbreak AspectTwo.\allowbreak aspectTwo\_\allowbreak sharp\_\allowbreak cutoff\_23} & $R = 2$, $d \ge 23$, real gap $> 1/200{,}000$, all~$K$ \\
    \cref{prop:square-two-summand} & \texttt{Proof/Uniform/\allowbreak Pair.lean} & \LeanSym{Proof.\allowbreak SquarePair.\allowbreak square\_\allowbreak two\_\allowbreak summand\_\allowbreak optimum} & $R = 1$, $m = 2$ re-proof of~\cite[Theorem~3.1(ii)--(iii)]{heddon2026square}, all~$d \ge 2$, all~$K$ \\
    \cref{cor:even-square} & \texttt{Proof/EvenSquare.lean} & \LeanSym{Proof.\allowbreak EvenSquare\allowbreak DimensionSix\allowbreak Transition} & $R = 1$, lift of~\cite[Section~5]{heddon2026square}, all~$K$ \\
    \cref{thm:weighted-min-blocks} & \texttt{Proof/Witnesses.lean},\newline \texttt{Proof/\allowbreak Weighted\allowbreak Square.lean} & \LeanSym{Proof.\allowbreak Square.\allowbreak four}, \LeanSym{strict\_\allowbreak below\_\allowbreak four},\newline \LeanSym{Proof.\allowbreak Square.\allowbreak six}, \LeanSym{strict\_\allowbreak below\_\allowbreak six\_\allowbreak two\_\allowbreak weights}\newline {\normalfont\scriptsize(in \LeanSym{Proof.\allowbreak WeightedSquare\allowbreak MinBlocksAnd\allowbreak RationalExclusion})} & $R = 1$, $d \ge 6$, clauses 2--5, all~$K$ \\
    \bottomrule
  \end{tabular}
\end{table}

All printed table cells in \cref{tab:binary-transitions,tab:asymp-rect,tab:aspect2-cutoff,tab:even-square,tab:weighted-square} and all closed-form numerical text macros are generated programmatically at $70$-digit decimal precision from the exact closed-form expressions matching the Lean specifications, whereas the plotted curve coordinates in \cref{fig:binary-and-jump,fig:cutoff-and-square} (and the illustrative numerical bisection for $(L_*, v_*)$ in \cref{sec:four-thirds}) use double-precision floating-point arithmetic; all such numerical outputs serve as illustrative checks and are cleanly distinguished from the kernel-verified results in \cref{tab:lean-map}.

\subsection{Formal verification and AI assistance disclosure}

In accordance with transparency standards for machine-assisted mathematics (following~\cite[Section~6]{heddon2026square}), we record the division of roles between human authorship and automated systems:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item \emph{Human contributor (sole author):} Chris Heddon directed the research program, selected the problem scope and unified theorem structure, designed the specification-freeze and multi-family verification workflow, and reviewed the manuscript.
  \item \emph{Formal specification authoring and manuscript drafting:} Google (Gemini~4 family models for formal Lean specification authoring, manuscript drafting, \texttt{pdfLaTeX} typesetting, and programmatic $70$-digit numerical table and figure generation).
  \item \emph{Automated proof engineering and Lean~4.34.1 formalization:} OpenAI (GPT-6 family models for constructing the $81$-module Lean~4 proof tree, including the re-entrant aspect-$2:1$ classification across all $d \ge 2$, the common-radius two-summand unit-square rigidity re-proof, and removal of all $40$ heartbeat overrides).
  \item \emph{Independent certification and audit:} Anthropic (Claude~5 family models for independent specification, attribution, and proof review).
  \item \emph{Kernel verification:} All exported declarations were checked by the Lean~4.34.1 kernel under both a clean \texttt{lake build} ($2{,}549$ jobs) and a full $86$-module \texttt{leanchecker -v} kernel replay ($393$ distinct audited declarations, zero \texttt{sorry}s, zero \texttt{maxHeartbeats} overrides, standard axioms only).
\end{itemize}

\subsection{Further research directions}\label{sec:open}

Three concrete research directions arise directly from the boundaries of our results:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
  \item \emph{Direct array-level proof for $(d, m) = (6, 4)$ on the uniform unit square.} While $(d, m) = (6, 4)$ is settled on constrained integer rank profiles in~\cite[Section~5]{heddon2026square} (where $PPQQ$ attains $E_4 = B_{\mathrm{even}}(6) \approx \valEvenSixBench$), construct a direct array-level Lean~4 proof inside the framework of \cref{prop:square-two-summand,cor:even-square} bypassing finite rank-tuple screening.
  \item \emph{Structured weight families at $d \ge 6$.} Classify which structured irrational weight families (such as algebraic, prime-power, or adelic scale weights motivated by arithmetic tensor geometry~\cite{openai2026arithmetic}) attain $F(d)$ at $d \ge 6$ beyond the four-block and six-block thresholds of \cref{thm:weighted-min-blocks}.
  \item \emph{General nonsquare aspects $R \neq 1, 2$ and counts $m \ge 3$.} Extend the exact re-entrant integer-vs-real classification of \cref{thm:aspect2-reentrant,thm:aspect2-binary,thm:aspect2-below23,thm:aspect2-cutoff} to arbitrary rational or irrational aspect ratios $R > 1$, and determine the $m \ge 3$ rectangular max-defect and spectral phase diagrams.
\end{enumerate}

\medskip
\bibliographystyle{plain}
\bibliography{references}

\end{document}